\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}
\newcommand{\Om}{\Omega}
\newcommand{\bc}{\bar c}
\newcommand{\bl}{\bar\lambda}
\newcommand{\bv}{\bar v}
\newcommand{\Ko}{\mathcal K}
\newcommand{\Qo}{\mathcal Q}
\newcommand{\Do}{\mathcal D}
\newcommand{\Lo}{\mathcal L}
\newcommand{\Bo}{\mathcal B}
\newcommand{\op}{\operatorname}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\ny}[1]{\lvert #1\rvert_Y}
\newcommand{\hh}[1]{h[#1]}
\newcommand{\scal}{S_{\rm sc}}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\newcommand{\frl}{\mathfrak l}
\newcommand{\frf}{\mathfrak f}
\newcommand{\frj}{\mathfrak j}
\newcommand{\frd}{\mathfrak d}
\newcommand{\sct}{\sigma_0}
\newcommand{\whV}{\widehat V}
\newcommand{\Ha}{\mathcal H}
\newcommand{\Pa}{\mathcal P}
\newcommand{\Ta}{\mathcal T}
\newcommand{\Astar}{a_{\rm e}}
\newcommand{\Winv}{C_{\rm inv}}
\newcommand{\Av}{\mathcal M}
\title{An unstable self-similar profile of the inviscid one-dimensional CCF equation}
\author{tloab}
\date{4 January 2027}
\begin{document}
\maketitle

\begin{abstract}
We construct a smooth odd derivative profile with similarity parameter
$\lambda$ in an interval of width less than $1.52\cdot10^{-14}$ containing
$0.605733701203225$ for the inviscid C\'ordoba--C\'ordoba--Fontelos
equation on the line. We prove that the linearization in fixed similarity
coordinates on odd $H^2$ has an algebraically simple eigenvalue in
$(0.36524829,0.36525165)$, distinct from the symmetry modes. A sine
expansion makes the subtracted Hilbert transform an isometry in a weighted
norm. An independent scalar coordinate accounts for its value at zero.
We bound all omitted frequencies by subtracting finite column energies
from a trace computed by a covariance equation. A multiscale approximation
sharpens the parameter by recentering inside the first uniqueness ball.
We also verify a contraction in a weighted physical $L^2$ space and
check the transport bounds a second time by polynomial ODE residuals.
A bordered inverse and a backward adjoint equation reduce the local spectral
count to one scalar analytic function. The finite inequalities are verified
by integer arithmetic.
\end{abstract}

\section{Statement and conventions}
C\'ordoba, C\'ordoba and Fontelos \cite{CCF} proved finite-time singularity
formation for a nonlocal transport equation. For numerical work on profile
selection see Eggers and Fontelos \cite{EF}. Wang, Lai, G\'omez-Serrano
and Buckmaster \cite{W23} computed an unstable profile; see also the
higher precision computations \cite{W25,WL25}. There are two issues for
the branch near $\lambda=0.6057$: a small residual must locate a smooth
solution, and a growth rate must persist in the spectrum at that solution.
We treat both using the same continuous kernel estimates. The input to
\code{verify_n1.py} consists of an explicit elementary function and two
finite trial vectors; none of the reported numerical spectra is used.
The refinement uses a second elementary function specified by integers
in \code{fit.json} and two exact rational corrections.

Castro, Enciso and Fern\'andez \cite{CEF} study H\"older regularity up to
blow-up for the inviscid equation with initial scalar $(1+x^2)^{-1}$.
Sanchez \cite{S26} treats fractional dissipation and compactly supported
initial data using an inviscid profile with $0.471324227764<\lambda<
0.471324227765$. Our parameter interval is disjoint from that one. Here the
scalar is exactly self-similar and grows sublinearly at spatial infinity.
Our spectral count is local in the complex plane. Neither result is needed
in the proof.

Write
\[
 H f(x)=\frac1\pi\op{p.v.}\!\int_{\RR}\frac{f(t)}{x-t}\dd t,
 \qquad U[f](x)=\int_0^x Hf(t)\dd t.
\]
At infinity, use symmetric cutoffs for even sublinear primitives. We seek
an even scalar $\theta$ solving $\theta_t-H\theta\,\theta_x=0$.
In derivative variables the stationary equation, with $c=1+\lambda$, is
\begin{equation}\label{steady}
 \mathcal F(\Om,c)=\Om+(cx-U[\Om])\Om'-H\Om\,\Om
                 =(v\Om)'-\lambda\Om=0,\qquad v=cx-U[\Om].
\end{equation}
We use $n=1$ as the label of the specified approximate profile, not as
a count of all branches or of its unstable eigenvalues. All decimal
endpoints in the statements are rationals. The complex disk below is
closed unless its interior is explicitly specified.

\begin{theorem}\label{main}
For the data $o$ in Section~\ref{input}, there exists a smooth real odd
solution of \eqref{steady}, with $\Om'(0)=o'(0)$ and $c=2H\Om(0)-1$.
The pair is unique among smooth real odd profiles and real parameters
with $\norm{\Om-o}_X\le 3\cdot10^{-8}$ in the norm of Section~\ref{space}.
On $x>0$ one has $\Om<0$, $v/\bv>0.9999999283$,
and, with $p=1/c$,
\begin{align*}
 0.60573370120321732816 &<\lambda<0.60573370120323245059,\\
 0.62276827051127158116 &<p<0.62276827051127744625.
\end{align*}
There is a constant $A_\infty>0$ such that
$\Om(x)=-A_\infty x^{-p}(1+O(x^{-p}))$ as $x\to\infty$.
For the $311$-term function $o_1$ of Section~\ref{multiscale} one has
\[
 \norm{\Om-o_1}_X<2.026\cdot10^{-13},\qquad
 \norm{\Om-o_1}_w<1.40441\cdot10^{-11},
\]
where the last norm uses $w^2\dd x$ on the positive half-line with
$w^2=x^{-4}+(1+x^2)^{-3/20}$.
For $t<T$ a self-similar solution is
\[
 \theta(x,t)=(T-t)^\lambda\Theta\big(x/(T-t)^c\big),\qquad
 \Theta(x)=\int_0^x\Om(y)\dd y.
\]
It has $\norm{\theta_x(\cdot,t)}_\infty=\norm\Om_\infty/(T-t)$. The
terminal cusp $\theta_T(x)=-A_\infty |x|^{1-p}/(1-p)$ satisfies
$\norm{\theta(\cdot,t)-\theta_T}_\infty=O((T-t)^\lambda)$ as $t\uparrow T$.

Let $\mathcal H=H^2_{\rm odd}(\RR;\CC)$. In similarity time
$-\log(T-t)$, the derivative linearization at fixed $c$ is
\begin{equation}\label{generator}
 \Lo f=-vf'+(H\Om-1)f+U[f]\Om'+(Hf)\Om,
 \qquad D(\Lo)=\{f\in\mathcal H:vf'\in\mathcal H\}.
\end{equation}
Its spectrum in $|\sigma-0.365|\le0.006$ consists of one algebraically
simple real eigenvalue
\[
                 0.36524829<\sigma<0.36525165 .
\]
This is distinct from the space dilation and time translation modes at
$0$ and $1$. There is a smooth growing odd mode modulo these symmetries.
Section~\ref{mode} specifies its normalization and an error bound. A
finite approximation to the fixed-coordinate mode with relative error
below $0.543\%$ in $L^2(2\dd u)$ is given in Section~\ref{physicalmode}.
\end{theorem}

The assertion is linear instability in similarity variables. In the scaling
comparison for a term $\Lambda^q\theta$, $\Lambda=(-\Delta)^{1/2}$, the
critical \emph{order} is $q=p>1/2$. In the notation $(-\Delta)^\alpha$
the corresponding exponent is $p/2$. The construction is inviscid.

\paragraph{Structure of the proof.}
We first solve the profile equation in a space $X$ without derivative
control. The inverse estimate is obtained in a larger Hilbert space $W$,
where it is possible to evaluate a full trace. Section~\ref{exist} lifts
the inverse back to $X$. Sections~\ref{multiscale} and~\ref{weighted}
use it to certify a more accurate center in two norms. Both contractions
locate the same solution. Section~\ref{replay} gives a second transport
calculation on the same scalar panels. Section~\ref{recovery} recovers the
sign, slope, smoothness and tail from the equation. For the spectral problem
the direction of transfer matters twice: Section~\ref{pencil} recovers domain regularity
from $X$, and Section~\ref{disk} transfers a resolvent pole from the bounded
pencil to the unbounded generator. The finite arithmetic rules appear in
Appendix~\ref{arith}.

\section{Analytic data}\label{input}
Set $L=5/4$, $s=x/L$, $\ell=\log s$, $\vartheta=2\arctan s$, $u=\vartheta/\pi$,
$C=\cos(\vartheta/2)$, $S=\sin(\vartheta/2)$, $d=S^2=s^2/(1+s^2)$.
A dot denotes $\partial_\ell=x\partial_x$. The data are the decimal
tokens \code{DATA_N1} of the verifier, parsed exactly. They define
\begin{align*}
 \nu&=2000000000000000/3211467402492067,\qquad
 (N_q)_{q=1}^9=(152,4,3,2,2,1,1,1,1),\\
 F_{b,j}&=(1-is)^{-b}\left(\frac{1+is}{1-is}\right)^j
        =C^b e^{i(2j+b)\vartheta/2},\qquad
 o=\sum_{q=1}^9\sum_{j=0}^{N_q-1}c_{qj}\Im F_{q\nu,j},\\
 \bc&=-2\sum c_{qj}-1=\frac{200716712657957292392750249}{125000000000000000000000000},
 \qquad \bl=\bc-1,\\
 \bv&=\bc x-U[o],\qquad a=\bv/x,\qquad B=\dot o-o,
 \qquad R=(1-Ho)o+a\dot o.
\end{align*}
The branch of the power is real positive at $s=0$. The analytic functions
$F_{b,j}$ decay in the upper half-plane and $H\Im F_{b,j}=-\Re F_{b,j}$
by the Cauchy integral formula. Hence $a(0)=\bl/2$ and $R'(0)=0$.
For each $q$, put $b=q\nu$, $b_{N_q}=0$ and
$b_j=(c_{qj}-(j+1)b_{j+1})/(j+b-1)$, descending in $j$.
The contribution to $a-\bc$ is
\[
  \frac1s\Im\sum_j b_j(1-is)F_{b,j}.
\]
Indeed the derivative in $s$ of $-i(1-is)F_{b,j}$ is
$(j+b-1)F_{b,j}+jF_{b,j-1}$, with the last term absent at $j=0$.
This also verifies the sign of the velocity used in the code.

\begin{lemma}\label{scalar}
On $s>0$ we have $a>0.15322$, $|R|<1.9\cdot10^{-8}$ and $|o|<1.599$;
$-0.298834330749117<o'(0)<-0.298834330749116$.
For $s\le2^{-26}$, $0.30<a<0.31$, $|o|\le s$,
$|a-\bl/2|\le4s^2/3$, $|B|\le4s^3$ and $|R|\le7s^3$.
For $s\ge 2^{47}$ we have $1.60<a<1.61$ and
\begin{equation}\label{far}
 (\max(|o|,|Ho|),|\bc-a|,|B|,|R|)
 \le (0.7,973,4,10^{-5})s^{-0.62}.
\end{equation}
\end{lemma}
\begin{proof}
Here and below finite arithmetic assertions are made by the named routines
of the verifier; Appendix~\ref{arith} gives the enclosure rules. At the
left end expand the complex sum through degree three in $is$ with real
coefficients $f_k$. A fourth derivative bound is
$D_4=\sum|c_{qj}|\prod_{i=0}^3(2j+q\nu+i)$: use the product rule on
$(1+is)^j(1-is)^{-j-q\nu}$ and majorize falling factorials by rising ones.
The routine \code{endpoints} checks $D_4<2184802$ and, with $e=2^{-26}$,
\[
 |f_1|+|f_3|e^2+D_4e^3/24<1,\quad |f_2|+D_4e^2/24<4,
 \quad 2|f_3|+D_4e/8<4.
\]
In particular $|Ho-Ho(0)|\le 4s^2$, so averaging gives the stated
bound on $a-a(0)$. Use $B=\int_0^s t\partial_t^2 o\dd t$, bounding
$|\partial_t^2 o|$ by $6|f_3|t+D_4t^2/2$. Since $1-Ho(0)+a(0)=0$,
$R=(1-Ho+a)o+aB$ has modulus at most $(16/3+4\cdot0.31)s^3$.

At the right end $s^{-\nu}\le s^{-0.62}\le2^{-29}$. For the first
family use $|e^{ij\vartheta}-(-1)^j|\le2j/s$; for the others take absolute
values and an extra factor $2^{-29}$. Let $P_o$ be the resulting bound
for $s^\nu\max(|o|,|Ho|)$ and $P_U=2\sum_{q,j}|b_j|$ for $s^\nu|\bc-a|$.
For $s^\nu|\dot o+\nu o|$ use
\[
 D=\sum_{q,j}|c_{qj}|\big((q-1)\nu 2^{-29}+(2j+q\nu)2^{-47}+q\nu 2^{-94}\big).
\]
The constants for $B,R$ are $(1+\nu)P_o+D$ and
$|1-\bc\nu|P_o+\bc D+2^{-29}(P_o^2+P_U(\nu P_o+D))$.
The latter is below $6.748\cdot10^{-6}$. In particular the decimal data
do not require the false identity $\bc\nu=1$.
On the intervening compact region \code{verify_profile} tests the entire
polynomial enclosures of $a,o,R$ on 252 panels. The two outer panel edges
$s_L,s_R$ obey $s_L<2^{-26}$ and $s_R>2^{47}$.
\end{proof}

\section{An augmented Hilbert space and a physical space}\label{space}
All formulae on the positive axis use the odd extension of the input. Put
\[
 \kappa=2/\pi,\quad m=4s/(\pi(1+s^2)),\quad 2\dd u=m\dd\ell,
 \quad Y=L^2((0,1),2\dd u),\quad W=\CC\oplus_2Y.
\]
For a physical input $f$ set $y=f/d$ and
\[
 \ny f=\norm{y}_Y=\norm{\chi f}_{L^2(\dd\ell)},\qquad
 \chi^2=m/d^2=(4/\pi)(1+s^2)s^{-3}.
\]
Let $s_*=\tan(7\pi/16)$, and define
\begin{align*}
 \hh f&=-\kappa\int_0^\infty f\dd\ell,\quad
 M(f)=\kappa\int_{s_*}^\infty |f|\dd\ell,\qquad
 S_\infty(f)=\op{ess\,sup}_{s\ge s_*}|f|,\\
 \mathfrak b(y,h,m_1,s_1)&=\max(y,h/b_h,m_1/b_m,s_1/b_s),
 \qquad (b_h,b_m,b_s)=(0.07,1.7,1),\\
 \norm f_X&=\mathfrak b(\ny f,|\hh f|,M(f),S_\infty(f)),\qquad Jf=(\hh f,f/d).
\end{align*}
Integrals written with $\dd\ell$ and limits in $s$ mean $\dd s/s$.
The space $X$ of finite norm is complete: intersect the weighted $L^2$
space with the two tail spaces and use
\begin{equation}\label{low}
 \kappa\int_0^{s_*}|f|\dd\ell\le C_0\ny f,\qquad
 C_0^2=(s_*-\arctan s_*)/\pi .
\end{equation}
This follows from $\kappa^2\chi^{-2}\dd\ell=d\dd s/\pi$.
The scalar component of $W$ is independent; we never identify $W$ with $JX$.
Real subspaces are used for the nonlinear problem. Bounds by absolute
values and Hilbert norms also hold for the indicated complex spaces.

Let $\mathcal C$ send the orthonormal sine basis $\sin(k\vartheta)$, $k\ge1$,
to $\cos(k\vartheta)$. It is an isometry from $Y$ onto the mean-zero
subspace. For $w=(h,y)\in W$ put
\[
 p_y(s)=\frac1s\int_0^s d(t)\mathcal Cy(t)\dd t,
 \qquad G_w=(h+p_y)/a.
\]
For $f$ with $\ny f<\infty$ and an absolutely convergent moment
(in particular for $f\in X$) the exact identities are
\begin{equation}\label{hilbert}
 Hf=\hh f-d\mathcal Cy,\quad U[f]/x=\hh f-p_y,\qquad
 g_f=2\hh f x-U[f]=\bv G_{Jf}.
\end{equation}
Indeed $H\sin(k\vartheta)=-\cos(k\vartheta)+(-1)^k$ by subtracting
the limiting constant of $e^{ik\vartheta}$ in the upper half-plane.
Multiplication by $d=(1-\cos\vartheta)/2$ gives
$H[d\sin(k\vartheta)]=(-1)^k-d\cos(k\vartheta)$, also for $k=1$.
To extend the subtracted identity, the map $y\mapsto f/x^2$ is bounded
from $Y$ to $L^2(\RR)$ since $f/x^2=y/(L^2(1+s^2))$.
For such $f$, symmetrization of the odd input gives, almost everywhere,
\[
 Hf-\hh f=\kappa\op{p.v.}\!\int_0^\infty
       \frac{x^2 f(t)}{t(x^2-t^2)}\dd t=x^2H[f(\cdot)/(\cdot)^2].
\]
The nonsingular term removed from the principal value is absolutely
integrable. Apply the $L^2$ Hilbert isometry to sine truncations of $y$
on the right of this last identity. The left side for each truncation is
$-d\mathcal C y_{\rm trunc}$, which converges in local $L^2$.
There is no need for their moments to converge. Integration gives the
formula for $U$; equivalently
\begin{equation}\label{logkernel}
 U[f](x)/x=-\frac1\pi\int_0^\infty
  \log\left|\frac{1+r}{1-r}\right| f(xr)\dd r.
\end{equation}
This primitive formula holds more generally for odd $L^2_{\rm loc}$ inputs
with $\int_1^\infty |f(t)|\dd t/t<\infty$. Indeed the unscaled kernel is
$\pi^{-1}\log|(x-t)/(x+t)|$ on $t>0$. For compactly supported inputs it
is continuous in $x$ as a local $L^2(\dd t)$ kernel, vanishes at zero and
has distributional derivative equal to the paired Hilbert kernel. The
tail and its derivative converge locally uniformly by the moment condition.

\begin{lemma}\label{gbound}
For $\norm f_X\le1$ we have $\norm{G_{Jf}}_\infty\le G<2.38857$.
\end{lemma}
\begin{proof}
The squared evaluation norm of $p$ on unrestricted cosine inputs of unit
$Y$ norm is
\begin{equation}\label{pbound}
 P(s)^2=\frac{\pi}{4s^2}\int_0^s\frac{t^4}{1+t^2}\dd t
 =\frac{\pi}{4s^2}(s^3/3-s+\arctan s)
 \le\min(\pi s^3/20,\pi s/12).
\end{equation}
It is increasing by the substitution $t=sr$. Up to $2s_*$ use
$(b_h+P(s))/a$ with right endpoint numerator and panel lower bound
for $a$; near zero use $P(s)\le0.4s^{3/2}$. For $s\ge2s_*$ set
$D(r)=\log|(1+r)/(1-r)|$. On $r<1/2$, $rD(r)/2\le0.275$; for
$r>1$, $rD(r)/2$ decreases and equals $\log 3$ at $2$. In $[1,2]$
charge $2\log(3)/r$ to the tail moment together with $r>2$.
The leftover integral on $[1/2,2]$ is at most
\[
 3\log3-\tfrac32\log(3/2)+\tfrac12\log2-2\log3\log2<\pi/2.
\]
Here the part $r<1/2$ with $sr\ge s_*$ can also be charged to $M$ at
the larger rate $1.1$. Equation~\eqref{logkernel} thus gives the upper bound
$(2b_h+0.275C_0+1.1 b_m+b_s/2)/a_*$, where
$a_*>1.1749904047$ is the computed lower bound for $a$ on $s\ge s_*$.
Take the maximum as in \code{schur} and \code{bilinear}.
\end{proof}

\section{Inverting the transport and eliminating derivatives}\label{transport}
We compute at just two real parameters $b=0$ and $b=\sct=73/200$.
Write $z=\bl-b$. For a source $f$ put
\begin{align}
 \Do_b q&=(\bv q)'-zq,\qquad V_b f=T/a,\nonumber\\
 \dot T&=(z/a-1)T+f,\qquad
 T(\ell)=\int_{-\infty}^{\ell}\exp\left(\int_j^\ell(z/a-1)\dd k\right)f(j)\dd j .\label{V}
\end{align}
Arguments in log variables here and below stand for evaluation at $x=L e^j$.
This solves $\Do_b V_b f=f$. In fact $\bv V_b f=xT$, which explains
the $-1$ in the exponent. A homogeneous solution behaves at zero as
$s^{z/a(0)-1}$ times a nonzero constant. Since $z/a(0)-1\le1$, it is
excluded by the $Y$ condition on physical inputs. Thus the left inverse is
unique even for distributional equations on the open half-line, whenever
the claimed solution belongs to this weighted space.

\paragraph{Travel time and integrating factor.}
Set $\tau(s)=\int_1^s a^{-1}\dd\ell$. Positivity of $a$ makes this the
inverse of $dx/d\tau=\bv$, $x(0)=L$. The routine \code{travel} encloses
$\tau,\mu$ on every panel, where $(\log\mu)'=(1-Ho)/\bv$ and
$\lim_{x\downarrow0}x\mu=1$. In fact, putting $a_0=\bl/2$,
\[
 \mu(Ls)=\frac{s a}{L s_L^2 a_0}\exp\{\delta_L-\bl(\tau-\tau(s_L))\},
 \qquad \delta_L=\int_0^{s_L}(2-\bl/a)\dd\ell,
 \qquad |\delta_L|\le5s_L^2 .
\]
Indeed $\partial_\ell\log(\mu/(sa))=-\bl/a$; the second-order
bound on $a-a_0$ makes the integral for $\delta_L$ convergent and
fixes the normalization. For $s\le s_L$ the same formula with $s_L$
replaced by $s$ at evaluation
gives the left cap; $\tau-\tau(s_L)-a_0^{-1}\log(s/s_L)$ has absolute value
at most $8s_L^2$. At the right end, by \eqref{far},
\[
 |\tau-\tau(s_R)-\bc^{-1}\log(s/s_R)|\le620\cdot2^{-29}.
\]
Consequently $\mu(Ls)/(s/s_R)^{1/\bc}$ lies between $3.86\cdot10^{8}$ and
$3.89\cdot10^{8}$ for $s\ge s_R$. The finite integrals give
$-64.008<\tau(s_L)<-64.007$, $22.502<\tau(s_R)<22.503$ and
$0.18803785<\mu(L)<0.18803786$ (the argument of $\mu$ here is physical).
For computation we use the equivalent local factors in \eqref{V}.

\paragraph{Operator bounds.}
Conjugating \eqref{V} by $\chi$ replaces $z/a-1$ by
$b_Y=z/a+d-5/2$. A Schur test uses the forward row integral, divided by
$a$ at the output, and the backward column integral, whose source is
$1/a$. The forward integral $P_1$ solves $\dot P_1=b_Y P_1+1$;
the integral $P_2$ of the squared exponential satisfies
$\dot P_2=2b_Y P_2+1$. The upper bound for $|T(s_*)|/\ny f$ is
\[
 T_*=\sqrt{P_2(s_*)\pi s_*^3/(4(1+s_*^2))}.
\]
The left and right exponents are bounded above by $-0.47,-1.10$,
respectively. For example start the forward integrals at $1/0.47$,
$1/0.94$ and the backward column at $1/(1.10\cdot1.60)$.
In either direction, over a length $\Delta$ with constant majorant $b_+$,
propagate nonnegative states of source $f_+$ by
\[
 y_{\rm out}\le e^{b_+\Delta}y_{\rm in}+f_+\int_0^\Delta e^{b_+r}\dd r.
\]
The comparison solution is monotone, so the larger endpoint bounds the
whole panel. The backward calculation uses distance from the right edge
as its increasing variable. Include the two half-lines by taking the maximum with
the corresponding equilibrium bound. \code{comparison} uses an interval
length for the exponential and the upper length for the integral.
The geometric mean of row and column bounds is denoted $V_Y$. Thus
$\ny{V_b f}\le V_Y\ny f$ even for inputs $f=d y$ with $y\in Y$ and
no moment assumption. One can first prove this for inputs of compact
support in $\ell$ and then pass to the limit; the squared-row estimate
also gives convergence in the defining integral at every finite $\ell$.

For $\delta=a_*-z>0$, integration of the absolute-value inequality in
\eqref{V} and comparison with the constant damping $\delta/a_*$ give
\begin{align}
 M(V_b f)&\le(\kappa T_*\ny f+M(f))/\delta,\nonumber\\
 S_\infty(V_b f)&\le\max(T_*\ny f/a_*, S_\infty(f)/\delta).\label{tailV}
\end{align}
For a sharper absolute moment use the adjoint kernel
\[
 m_0(j)=\int_j^\infty e^{\int_j^\ell(z/a-1)\dd k}\,a(\ell)^{-1}\dd\ell.
\]
It is at most $1/\delta$ on the tail. Propagate it backwards by the same
comparison rule with $b_+=\sup(z/a-1)$. By Tonelli and Cauchy--Schwarz,
\begin{equation}\label{MV}
 \kappa\int_0^\infty |V_b f|\dd\ell\le M_V\ny f+M(f)/\delta,
 \qquad M_V^2=\frac1\pi\int_0^{s_*} d(s)m_0^2\dd s .
\end{equation}
Use the exact primitive $s-\arctan s$ for the weight. On $s\le s_L$,
$m_0\le(m_0(s_L)+1/(0.30\cdot1.02))(s_L/s)^{1.02}$; use $d\le s^2$
and $3-2(1.02)=0.96$. In particular $V_b:X\to X$. The enclosures from
\code{schur} are as follows (entries in upper-bound tables are rounded up).
\begin{center}
\begin{tabular}{crrrrr}
\toprule $b$ &row&column&$V_Y$&$T_*$&$M_V$\\\midrule
$0$&36.361&10.900&19.908&2.315&9.021\\
$0.365$&7.093&7.093&7.093&1.198&1.946\\\bottomrule
\end{tabular}
\end{center}

\paragraph{The derivative-free equations.}
Define $K_b:W\to X$, $\Ko_b=JK_b$, and a bilinear map on $X$ by
\begin{align}
 F_y&=o\,p_y/a,\qquad D_b y=F_y+zV_b F_y,\quad r_b=V_b B,\nonumber\\
 K_b(h,y)&=D_b y+h r_b,\qquad
 \Qo_b(f,g)=G_{Jf}g-V_b[(2\hh f-zG_{Jf})g].\label{Q}
\end{align}
These maps are bounded: use \eqref{pbound}, \eqref{far}, Lemma~\ref{scalar}
and \eqref{V}--\eqref{MV}. For instance $F_y=O(s^{5/2})$ at zero and
$O(s^{-0.12})$ at infinity for unit $y$. Directly in distributions,
\begin{align*}
 \Do_b K_b Jf&=\hh f B+(xp_y o)'=(g_f o)'-2\hh f o,\\
 \Do_b\Qo_b(f,g)&=(g_f g)'-2\hh f g .
\end{align*}
Set $\Om=o+\eta$ and $c=\bc+2\hh\eta$. Expanding the divergence equation
and using the uniqueness after \eqref{V} gives the equivalence
\begin{equation}\label{fixed}
 (I+K_0J)\eta=-V_0R-\Qo_0(\eta,\eta).
\end{equation}
All products in the divergence formulation are locally integrable. No
derivative of an arbitrary element of $X$ occurs in \eqref{fixed}.
The same calculation gives the slope-fixed linear pencil in
Section~\ref{pencil}.

For two inputs in the unit ball of $X$, write $D=2b_h+zG$. The four bounds
on \eqref{Q}, in the order $Y$, moment, tail mass, tail supremum, are
\begin{align}
 Q_Y&=G+V_Y D,\qquad Q_M=Gb_m+D(\kappa T_*+b_m)/\delta,\nonumber\\
 Q_S&=Gb_s+D\max(T_*/a_*,b_s/\delta),\nonumber\\
 Q_h&=\min(C_0Q_Y+Q_M,\ G(C_0+b_m)+D(M_V+b_m/\delta)).\label{qbounds}
\end{align}
Indeed the second bound for $Q_h$ uses \eqref{MV} before addition of
the direct product. We put $Q_X=\mathfrak b(Q_Y,Q_h,Q_M,Q_S)$.

\section{A continuous certificate for the infinite matrix}\label{trace}
\subsection{The full trace}
For this subsection allow the cosine input $q$ in $p$ to be arbitrary in
$Y$, including constants. Thus $\dot p=-p+d q$. Write
$j=aV_b F_y$, $\dot j=(z/a-1)j+F_y$. Track also the partial moment of
$D_b$, denoted by $k$. The panel variable $t\in[-1,1]$ is affine in
$u\in[l,r]$. Set $w=r-l$, $\Delta=\pi w/4$, $D_\ell=\Delta/(CS)$;
then $2\dd u=w\dd t$, $\dd\ell=D_\ell\dd t$. For a fixed positive
panel scale $s_c$ let $\rho=s/s_c$, $E(0)=1$,
$\partial_t\log E=(z/a-1)D_\ell$ and take the states $P=\rho p$, $T=j/E$.
In the following panel equations primes mean $\partial_t$:
\begin{align}
 A&=\rho d D_\ell,\quad B_1=oD_\ell/(a\rho E),\quad
 U_1=o/(a\rho d),\quad V_1=zE/(ad),\quad H_1=-\kappa dD_\ell,\nonumber\\
 P'&=Aq,\quad T'=B_1P,\qquad Y_D=U_1P+V_1T=D_b y/d,\quad k'=H_1Y_D .\label{states}
\end{align}
Here and below the notation $D_b y$ on unrestricted inputs denotes the
same formula applied to $q$ in place of $\mathcal Cy$. The initial
kernels at any finite left edge are supported to its left, including
the contribution from the cap at the origin.

Each state is a linear functional of the input, represented by a real
kernel in $Y$. Denote their Gram entries by $[P,T]$ etc. They satisfy
\begin{align}
 [P,P]'&=A^2/w,& [P,T]'&=B_1[P,P],& [T,T]'&=2B_1[P,T],\nonumber\\
 {}[P,k]'&=H_1[P,Y_D],& [T,k]'&=B_1[P,k]+H_1[T,Y_D],&
 [k,k]'&=2H_1[k,Y_D].\label{cov}
\end{align}
To see this, the kernel added to $P$ on $[t,t+h]$ is $A/w$ on that
interval, orthogonal to all previous kernels. Its squared norm is
$\int_t^{t+h} A^2/w$. The other two states have norm-continuous kernel
derivatives and the mixed increment terms are $o(h)$. This proves
\eqref{cov} without differentiating point evaluations on $L^2$. For
example $[P,Y_D]=U_1[P,P]+V_1[P,T]$, and
$[Y_D,Y_D]=U_1[P,Y_D]+V_1[T,Y_D]$. All the coefficients are real;
the kernel norms are unchanged on complexification.
At panel changes undo the factors $\rho,1/E$ and apply the next ones to
each entry. Integrating $w[Y_D,Y_D]$ and reading the last $[k,k]$ gives
the squared Hilbert--Schmidt norm $D_2$ and squared functional norm $h_2$
for outputs up to $s_R$, including the initial cap. This is Parseval in
the input variable followed by Tonelli. The moment is squared \emph{after}
accumulation, so all cross terms between panels are included.

The routine \code{generate} also bounds the output on $s\ge s_*$:
\begin{equation}\label{massKS}
 M(K_b w_0)\le M_D\norm y_Y+M_r|h|,\qquad
 S_\infty(K_b w_0)\le S_D\norm y_Y+S_r|h|,\quad w_0=(h,y).
\end{equation}
Use the square root of the panel upper bound on $d^2[Y_D,Y_D]$, and
the interval range of $r_b$. For $M$ sum these bounds multiplied by
$\kappa$ times the log length. The same calculation gives $M,S_\infty$
for $V_bR$.

\subsection{End caps for all frequencies}
All left estimates below refer to $s\le s_L$. If $|f|\le C s^q$,
$q>1.02$, then $|aV_b f|\le C s^q/(q-1.02)$ since $z/a-1\le1.02$.
For arbitrary unit cosine input, \eqref{pbound} gives
\[
 \norm p\le0.4s^{3/2},\quad \norm j\le s^{5/2},\quad
 \norm{D_b(\cdot)(s)}\le (0.4+0.606)s^{5/2}/0.30,\quad \norm k\le2s^{5/2}.
\]
The norms here are kernel norms. Products of these bounds initialize the
Gram entries by symmetric intervals. The initial contribution to $D_2$
is at most $12s_L^2$ by integration against $\chi^2\dd\ell$.
For a single cosine of modulus at most one, $|p|\le s^2/3$, $|j|\le s^3$,
$|k|\le s^3$. For $r_b$ and $V_bR$ the state and moment are bounded by
$4s^3$ and the initial squared $Y$ norm by $100s_L^3$ each.

On $s\ge s_R$, write $\xi=\log(s/s_R)$, $\beta=0.60$, $a_F=1.60$.
For a state $\dot T=(z/a-1)T+f$ with initial norm at most $T_0$ and
$\norm f\le F_0e^{-q\xi}$, the bounds for $\sup\norm T$ and
$\int\norm T\dd\xi$ are
\begin{equation}\label{farstate}
 U_T=\max(T_0,F_0/\beta),\qquad I_T=(T_0+F_0/q)/\beta .
\end{equation}
Use $1/a_F$ for conversion to $T/a$, and add the direct term if the
output is $f+zT/a$. Multiply the integral bound by $\kappa$ for moments;
multiply the supremum by $\sqrt{2/s_R}$ for the physical $Y$ norm since
$\int_{s_R}^\infty\chi^2\dd\ell=(4/\pi)(s_R^{-1}+s_R^{-3}/3)$.
For $F_y$ use $P(s)\le0.52\sqrt{s}$ and $s_R^{-0.12}\le1/48$:
$(F_0,q)=(0.7\cdot0.52/(48a_F),0.12)$. This bounds the full kernel norm,
not just each column. For a single cosine one can instead use
$(0.7\cdot2^{-29}/a_F,0.62)$ since $|p|\le1$. For $B,R$ use
\eqref{far}. Write $T_D,T_h$ for the resulting $Y$ and moment caps for
the full kernel and $T_{r,Y},T_{r,h}$ for the rank column.

\begin{center}
\begin{tabular}{crrrr}
\toprule $b$&$D_2$&$h_2$&$T_D$&$T_h$\\\midrule
$0$&30.464165&12.894234&$8.17\cdot10^{-10}$&0.042331\\
$0.365$&10.038214&1.646557&$6.27\cdot10^{-10}$&0.031863\\\midrule
$b$&$M_D$&$M_r$&$S_D$&$S_r$\\\midrule
$0$&1.512253&0.353386&0.821137&0.148113\\
$0.365$&0.952752&0.780868&0.274918&0.626720\\\bottomrule
\end{tabular}
\end{center}

\subsection{Finite columns and their complement}
Use $M_0=64$. The synthesis isometry $S_0:\CC^{65}\to W$ has first
column the scalar unit and remaining columns the first $64$ sines.
Let $P_0=S_0S_0^*$, $P_1=I-P_0$. This use of $P_i$ is independent of
the row integrals above. The program \code{build} propagates
\eqref{states} with $q=\cos(k\vartheta)$, $0\le k\le64$, and the
rank column separately. For the omitted-input estimate, subtract from
$D_2$ a lower bound $L_D$ for the sum of the squared column norms on the
finite panels; from $h_2$ subtract a lower bound $L_h$ for the squared
column moments up to $s_R$. Both sums include the constant cosine with
weight $1/2$ (its squared norm is two); neither includes the rank column.
The missing-input bounds are therefore
\begin{equation}\label{high}
 d_1=\sqrt{D_2-L_D}+T_D,\quad h_1=\sqrt{h_2-L_h}+T_h,\quad
 \norm{\Ko_bP_1}\le e_H=\sqrt{d_1^2+h_1^2},\quad
 \norm{P_1\Ko_bP_1}\le d_1 .
\end{equation}
Indeed the cosine system with the constant is complete, and the tails
outside $s_R$ are added by the triangle inequality. The extra left part
of $D_2$ only weakens the lower subtraction.

Let $\widetilde S,\widetilde K$ be the dyadic synthesis and output arrays
of \code{columns.py}, viewed as columns of $W$. On each panel the row
coordinates are coefficients in the orthonormal Legendre basis, not nodal
values. The scalar output is a further row. In Hilbert--Schmidt norm
\[
 \norm{S_0-\widetilde S}_{\rm HS}\le\rho_S,\qquad
 \norm{\Ko_b S_0-\widetilde K}_{\rm HS}\le\rho_K.
\]
Appendix~\ref{arith} gives the panel rounding bounds. The omitted sine
norm squared is bounded by $2\pi^2\sum_{k=1}^{64}k^2(u_L^3+(1-u_R)^3)/3$.
For the $Y$ part of $\rho_K$ add
$\sqrt{12s_L^2+100s_L^3}+T_{r,Y}+T_D$; the scalar error is the Euclidean
norm of the individual moment errors, with the single-cosine caps.

\begin{center}
\begin{tabular}{crrrrr}
\toprule $b$&$\rho_S$&$\rho_K$&$d_1$&$h_1$&$e_H$\\\midrule
$0$&$1.745\cdot10^{-10}$&$6.642\cdot10^{-8}$&0.367260&0.185094&0.411265\\
$0.365$&$1.745\cdot10^{-10}$&$2.636\cdot10^{-8}$&0.367134&0.136538&0.391702\\\bottomrule
\end{tabular}
\end{center}

\subsection{Right inverse estimate at zero}\label{inverse}
Set $b=0$. Use a proposed dyadic inverse $A$ of
$\widetilde B=I+\widetilde S^*\widetilde K$, extended as
$\mathcal A=S_0 A S_0^*+P_1$. The actual matrix $A$ is nonsingular
by integer elimination. For $E_R=I-(I+\Ko_0)\mathcal A$ use
\begin{align*}
 e_{00}&=\norm{I-\widetilde BA}_F+
       (\rho_K+\rho_S\norm{\widetilde K}_F)\,a_A,\\
 e_L&=\norm{\widetilde S(A-I)+\widetilde K A}_F+
              \rho_S\norm{A-I}_F+\rho_K a_A,\qquad
 a_A=\max(1,\norm{A^*A}_F^{1/2}).
\end{align*}
Here $F$ as a norm subscript denotes Frobenius norm. These bound
$\norm{P_0 E_R P_0}$ and $\norm{E_RP_0}$, respectively; the latter includes
the entire lower-left block. By \eqref{high},
\[
 \norm{E_R}\le Z=\sqrt{e_L^2+e_H^2}<0.415576,\qquad
 \begin{pmatrix}\norm{P_0E_RP_0}&\norm{P_0E_RP_1}\\
 \norm{P_1E_RP_0}&\norm{P_1E_RP_1}\end{pmatrix}
 \le\begin{pmatrix}8.18\cdot10^{-7}&0.411265\\0.059699&0.367260\end{pmatrix}
\]
entrywise. These are continuous operator bounds. In particular the upper
right estimate is a bound on the whole high-input column.

For $\Winv=(I+\Ko_0)^{-1}=\mathcal A(I-E_R)^{-1}$ the program also uses
the two row norms $l_0,l_1$ of the nonnegative comparison inverse
\[
 \begin{pmatrix}1-e_{00}&-e_H\\-e_L&1-d_1\end{pmatrix}^{-1}.
\]
The determinant exceeds $0.60818$. Taking the smaller of this estimate
and the Neumann bound gives
\begin{equation}\label{inversebounds}
 \norm{\Winv}\le C_y<14.93947,\qquad
 \norm{\op{row}_0 \Winv}\le C_h<0.55765.
\end{equation}
Indeed one may use $\sqrt{a_A^2 l_0^2+l_1^2}$ and
$\norm{\op{row}_0 A}_2 l_0$. All numerical products in \code{calculate}
use integers. Surjectivity on $W$ by itself would not imply invertibility;
here $\mathcal A$ is invertible and $I-E_R$ is invertible.

\section{Existence in the physical space}\label{exist}
\subsection{Inverse and the nonlinear estimate}
The bounded operator $T_0=I+K_0J$ on $X$ satisfies
\begin{equation}\label{lift}
 T_0^{-1}=I-K_0 \Winv J,\qquad JT_0^{-1}=\Winv J.
\end{equation}
Both statements follow by multiplication, using $\Winv=(I+JK_0)^{-1}$.
In particular the moment in the answer is the integral of its physical
component, even though the auxiliary inverse was constructed on a larger
space. If $f$ has bounds $(y,h,m_1,s_1)$ on its four components, then for
$q=T_0^{-1}f$, writing $w=(y^2+h^2)^{1/2}$, we may use
\begin{equation}\label{liftbound}
 \begin{split}
 y'&=C_y w,\qquad h'=C_h w,\\
 m'&=m_1+M_D y'+M_r h',\qquad s'=s_1+S_D y'+S_r h'.
 \end{split}
\end{equation}
The last line uses $q=f-K_0Jq$ and \eqref{massKS}. Applying this rule
to \eqref{qbounds}, \code{bilinear} and \code{lift} give, at $b=0$,
\begin{align*}
 (Q_Y,Q_h,Q_M,Q_S)&\le(33.979,25.689,12.907,5.515),\\
 \norm{T_0^{-1}\Qo_0}_{X\times X\to X}&\le Q_I<636.368,\qquad
 \norm{h\circ T_0^{-1}\Qo_0}_{X\times X\to\CC}\le Q_{I,h}<23.754 .
\end{align*}
The bilinear norms use the product of the two input norms.

\subsection{A directed residual test}
To bound $q=T_0^{-1}V_0 R$ more accurately than by a worst-case inverse
estimate, take the 193 integers \code{TRIAL_N1} divided by $2^{96}$ as a
vector $u=(u_h,u_y)\in W$, scalar first and then 192 sine coefficients.
Set
\begin{equation}\label{directed}
 \Phi=V_0(R-u_h B-\bl F_{u_y})-F_{u_y},\qquad
 \rho=\norm{J\Phi-u}_W.
\end{equation}
This tests the residual on the whole half-line. Since
$Jq-u=\Winv(J\Phi-u)$ and $q=\Phi-K_0(Jq-u)$,
\begin{align*}
 \ny q&\le\norm{u_y}_Y+C_y\rho,\qquad |\hh q-u_h|\le C_h\rho,\\
 M(q)&\le M(\Phi)+(M_D C_y+M_r C_h)\rho,\\
 S_\infty(q)&\le S_\infty(\Phi)+(S_D C_y+S_r C_h)\rho .
\end{align*}
In particular no relation between $u_h$ and the moment of $d u_y$ is assumed.
The routine \code{linear_residual} integrates the square of $\Phi/d-u_y$
directly on each panel; endpoint estimates for finite trials are detailed
in Appendix~\ref{arith}. Its bounds include
\[
 \rho<4.96\cdot10^{-11},\qquad M(\Phi)<3.669\cdot10^{-9},\qquad
 S_\infty(\Phi)<1.201\cdot10^{-9}.
\]
In \code{polish} the four bounds give
\begin{align}
 \norm q_X&\le Y_I<2.415\cdot10^{-8},&
 2.946\cdot10^{-12}&<\hh q<5.819\cdot10^{-11},\nonumber\\
 M(q)&<4.798\cdot10^{-9},& S_\infty(q)&<1.813\cdot10^{-9}.\label{qcert}
\end{align}
The smaller quantity $\rho$ is a trial defect, not a bound on $\norm q_X$.
For comparison the original transported source satisfies
$3.30684\cdot10^{-8}<\ny{V_0R}<3.30686\cdot10^{-8}$ (entry \code{FY}
of \code{numbers-0.json}). Both directions hold: in \code{generate} the
squared norm is integrated with interval signs retained and the two cap
contributions are enclosed by symmetric intervals about zero. For the
alternative norm $\norm f_{w}^2=\int_0^\infty[x^{-4}+(1+x^2)^{-3/20}]
|f(x)|^2\dd x$ one has
\[
 \ny f^2=\frac4\pi\int_0^\infty (L^3 x^{-4}+Lx^{-2})|f(x)|^2\dd x
 \le\frac{4(L^3+L)}\pi\norm f_w^2 .
\]
Indeed $x^{-2}\le x^{-4}$ up to one and $x^{-2}\le2(1+x^2)^{-3/20}$
beyond one, with $2L\le L^3+L$. Thus $\norm{V_0R}_w>1.63\cdot10^{-8}$ for this particular
167-term input, regardless of the accuracy of the inverse proposal.

\begin{proposition}\label{ball}
Equation~\eqref{fixed} has a unique solution in the real closed $X$-ball
of radius $r=3\cdot10^{-8}$. Its velocity satisfies the bound in
Theorem~\ref{main}, and its parameters satisfy the preliminary estimates
\begin{align*}
 0.60573370114724 &<\lambda<0.60573370125781,\\
 0.62276827049010 &<p<0.62276827053299 .
\end{align*}
\end{proposition}
\begin{proof}
Use $\eta\mapsto-q-T_0^{-1}\Qo_0(\eta,\eta)$. With the unrounded bounds
from \eqref{liftbound} and \eqref{directed}, the last tests in \code{polish}
are
\begin{align*}
 Y_I+Q_I r^2-r&<-5.85\cdot10^{-9},& 2Q_I r&<0.00003819,\\
 (4Y_I Q_I)^{-1}&>16268,& 1-Gr&>0.9999999283 .
\end{align*}
The first two imply the claim by contraction. The third is the margin
in the discriminant of this particular quadratic; the last bounds
$v/\bv=1+G_{J\eta}$ from below. For the parameter use the signed interval
for $\hh q$ before outward decimal display:
\[
 \abs{\lambda-(\bl-2\hh q)}\le 2Q_{I,h} r^2.
\]
Inverting $1+\lambda$ gives the preliminary interval for $p$.
\end{proof}

\section{A multiscale center and a sharper parameter}\label{multiscale}
The preceding inverse is accurate enough to work about a different
explicit function. The change of center enters only as a small coefficient
in a bilinear map. This avoids having to repeat the infinite matrix
calculation. All enclosures in this section are from \code{dense_check.py}.

\subsection{Data and identities}
In \code{fit.json} divide the integer \code{p} and the $311$ entries of
\code{coeff} by $2^{216}$ to obtain $\nu_1$ and a row $b$ of proposed
coefficients. Put $c_1=1/\nu_1$, $\lambda_1=c_1-1$; these are parameters
of the approximation. In the notation $F_{\gamma,j}(s)$ of
Section~\ref{input}, the ordered list of basis elements is
\begin{align*}
 &\Im F_{q\nu_1,j}(s),\quad 1\le q\le9,\quad 0\le j<N'_q,\qquad
 (N'_q)=(216,4,3,2,2,1,1,1,1),\\
 &\Im F_{2,k-1}(s/T),\quad T=2^{4+3i},\quad 0\le i\le7,\quad 1\le k\le10.
\end{align*}
For a row $b$ let $m(b)$ denote the slope in $s$, the sum of the
coefficients times $(2j+\gamma)/T$ with $T=1$ in the first line.
Add to the first two entries respectively
\begin{equation}\label{twocorrections}
 d_0=\delta-d_1,\qquad d_1=\tfrac12(L\,o'(0)-m(b)-\nu_1\delta),\qquad
 \delta=-\tfrac12(1+c_1)-\sum b_i .
\end{equation}
The routine \code{exact_data} checks both corrections are smaller in
modulus than $8\cdot2^{-216}$. For the resulting function $o_1$ we have
\[
 o_1'(0)=o'(0),\qquad 2Ho_1(0)-1=c_1,\qquad c_1\nu_1=1
\]
as rational identities. No property of the fitting method, even the
accuracy of its equations at its own nodes, is used. Write
$v_1=c_1x-U[o_1]$, $a_1=v_1/x$, $B_1=\dot o_1-o_1$ and
$R_1=(1-Ho_1)o_1+a_1\dot o_1$. In formulas indexed by the center
$i=0,1$, the data at $i=0$ are $o,\bc,\bl,\nu,\bv,a,B,R$;
in particular $a_0(s)$ in these formulas means $a(s)$, not $a(0)$.

The extra scales use the same Hilbert identity, by dilation. Put
$\varphi=2\arctan(s/T)$, $A=T^2 C^2/(T^2 C^2+S^2)$ and
$u_k=\sin(k\varphi)/\sin\varphi$. Then $u_0=0$, $u_1=1$,
$u_{k+1}=2(2A-1)u_k-u_{k-1}$, $\cos(k\varphi)=(u_{k+1}-u_{k-1})/2$.
For one such basis element $b_k$ the routines use
\begin{align*}
 b_k&=A\sin\varphi\,u_k,& Hb_k&=-A\cos(k\varphi),\\
 \dot b_k&=kA\sin\varphi\cos(k\varphi)-2(1-A)b_k,&
 -U[b_k]/x&=A u_k/k .
\end{align*}
Indeed $\partial_s\varphi=2A/T$, $\dot\varphi=\sin\varphi$ and the
primitive of $A\cos(k\varphi)$ starting at zero is $T\sin(k\varphi)/(2k)$.
This representation in \code{supplement} avoids division by a small sine.

\subsection{Panels and two analytic ends}\label{denseends}
Use central knots $j/128$, $8\le j\le120$. Adjoin $m2^{-j}/4$ for
$4\le m\le7$, $5\le j\le40$, and their reflections at the right with
$5\le j\le80$. These $560$ panels have outer edges $s_-<e=2^{-38}$
and $s_+>F=2^{79}$. The arithmetic is that of Appendix~\ref{arith};
for the longest family the trigonometric recurrence restarts at $j=160$
with the rotation enclosed by binary powering. The old data are evaluated
again on these very panels, so differences use the same local variable.

At the left end the estimates in Lemma~\ref{scalar} apply to both
functions with this $e$. For each extra scale the Taylor coefficients
of degree $j$ acquire $T^{-j}$ and the fourth derivative bound acquires
$T^{-4}$. The total fourth derivative bound for $o_1$ is below $2266665$.
Put $\Delta=o_1-o$. Since its slope vanishes, integrating
$\partial_s(\Delta/s)=(B_1-B)/s^2$ gives $|\Delta|\le4s^3$.

Here is the sharper right-end calculation in \code{large_end}. In this
paragraph omit the subscript on the data of either center. Take
$\alpha=0.62$, $\beta=0.60$, $D(t)=2^{-\lfloor79t\rfloor}$ for $t\ge0$,
so $s^{-t}\le D(t)$ on the cap. We bound
\begin{align*}
 \max(|o|,|Ho|)&\le P_o s^{-\alpha},& |c-a|&\le P_U s^{-\alpha},&
 |\dot o+\nu o|&\le D_o s^{-2\alpha} .
\end{align*}
For a row $b$ write $A(b)=|\sum_j(-1)^j b_j|+\sum_j 2j|b_j|/F$.
By the phase estimate in Lemma~\ref{scalar}, one fractional family of
exponent $\gamma=q\nu$, coefficient row $b$ and primitive row $b'$ from
Section~\ref{input} contributes to $P_o,P_U$ at most
$A(b)D((q-1)\alpha)$ and $2A(b')D((q-1)\alpha)$ respectively. For $D_o$
use the sum of
\begin{align*}
 &(\gamma-\nu)A(b)D(\max(q-2,0)\alpha),\\
 &\sum_j |b_j|\big((2j+\gamma)D(1-\alpha)+\gamma D(2-\alpha)\big).
\end{align*}
This follows by first adding $\gamma o$ to the log derivative in this
family and using $CS\le1/s$, $C^2\le1/s^2$. For a rational term of
index $k$ and coefficient $b_k'$ use $T^2|b_k'|D(2-\alpha)$ for each
of $P_o,P_U$, and $T^2|b_k'|(2k+2+\nu)D(2-2\alpha)$ for $D_o$, since
$|u_k|\le k$. The resulting bounds at both centers are
\begin{align*}
 P_o&<0.700,\qquad P_U<3.709,\qquad D_o<0.100,\qquad 1.60<a<1.61,\\
 |R|&\le r_1s^{-\alpha}+r_2s^{-2\alpha},\qquad r_1=|1-c\nu|P_o,\\
 r_2&=cD_o+P_o^2+P_U(\nu P_o+D_o D(\alpha))<2.264 .
\end{align*}
The coefficient $r_1$ is positive and below $7.678\cdot10^{-12}$ at
the old center, exactly zero at the new one. Combining the two caps
with the whole-panel tests gives
\begin{equation}\label{densepoint}
 \inf a_1>0.15322473766,\qquad \sup|R_1|<9.392\cdot10^{-13} .
\end{equation}

\subsection{Transport across the two centers}
Write $V^{(1)}$ for \eqref{V} with $a_1,\lambda_1$ in place of $a,z$;
it inverts $\Do^{(1)}q=(v_1 q)'-\lambda_1 q$. We compute $V_0 R$,
$V^{(1)} R_1$ and $V_0 R_1$ separately. The last one, called \code{mixed},
is needed for the old inverse. For any of these outputs $q=T/a_i$,
the left bound is $|T|\le4s^3$, $|q|\le14s^3$. On the right put
$\xi=\log(s/s_+)$; using the coefficients of the \emph{forcing} above,
\begin{equation}\label{densecap}
 |q|\le A_+ e^{-\beta\xi},\qquad
 A_+=\frac1{1.60}\left(|T(s_+)|+
 \frac{r_1 D(\alpha)}{\alpha-\beta}+
 \frac{r_2 D(\alpha)^2}{2\alpha-\beta}\right).
\end{equation}
Indeed $\lambda_i/a_i-1\le-\beta$ there, so one can factor the
exponential out of the variation of constants integral. The cap bounds
for the squared $\ny{\cdot}$ norm are
$14^2\cdot2\kappa(e^3/3+e^5/5)$ and $2A_+^2/s_+$; for the absolute
moment they are $14\kappa e^3/3$ and $\kappa A_+/\beta$.
On finite panels use \eqref{V}, integrating the squared norm and signed
moment with their intervals and bounding $M,S_\infty$ as in
\eqref{massKS}. For $\Delta$ use the same rules with left coefficient
$4$, right coefficient $2D(\alpha)$ and rate $\alpha$. Its signed moment
is exactly $(c_1-\bc)/2$. The results include
\begin{center}
\begin{tabular}{crrrr}
\toprule Function & $\ny{\cdot}$ & $|h|$ & $M$ & $S_\infty$\\\midrule
$V_0R_1$ & $6.723\cdot10^{-15}$ & $8.744\cdot10^{-16}$ &
 $1.092\cdot10^{-14}$ & $1.107\cdot10^{-14}$\\
$\Delta$ & $2.340750\cdot10^{-8}$ & $3.022\cdot10^{-11}$ &
 $3.030\cdot10^{-9}$ & $1.124\cdot10^{-9}$\\\bottomrule
\end{tabular}
\end{center}

\subsection{Inclusion and parameter enclosure}\label{recenter}
Write $e_1=\Om-o_1$, and let $D$ now denote an upper bound for
$\norm\Delta_X$. Expand the divergence equation about $o_1$, but apply
$V_0$. Equivalently, subtract
$V_0 R_1=V_0R+T_0\Delta+\Qo_0(\Delta,\Delta)$ in \eqref{fixed}. This gives
\begin{equation}\label{mixed}
 T_0e_1=-V_0 R_1-\Qo_0(\Delta,e_1)-\Qo_0(e_1,\Delta)-\Qo_0(e_1,e_1).
\end{equation}
Let $y,h_y$ bound the $X$ norm and absolute moment coordinate of
$T_0^{-1}V_0R_1$ by \eqref{liftbound}. Set $r_1'=2y$, $z_1=2Q_I D$.
With the unrounded enclosures, \code{compare_profile} gives
\begin{align*}
 D&<2.340750\cdot10^{-8},\quad y<1.013\cdot10^{-13},\quad h_y<3.781\cdot10^{-15},\\
 y+(z_1+Q_I r_1')r_1'-r_1'&<-1.012\cdot10^{-13},\qquad z_1+2Q_I r_1'<0.000029792,\\
 \frac{(1-z_1)^2}{4Q_I y}&>3.8787\cdot10^{9} .
\end{align*}
Thus applying $T_0^{-1}$ to the right side of \eqref{mixed} gives a contraction on
the ball of radius $r_1'<2.026\cdot10^{-13}$. Since
$D+r_1'<2.340770\cdot10^{-8}<3\cdot10^{-8}$, Proposition~\ref{ball}
identifies its solution with the original one. In particular
\begin{align*}
 |\hh{e_1}|&\le h_y+Q_{I,h}(2D+r_1')r_1'<3.781\cdot10^{-15},\\
 \lambda&=c_1-1+2\hh{e_1},\qquad p=1/(1+\lambda).
\end{align*}
Evaluation before decimal rounding gives the parameter intervals of
Theorem~\ref{main} and
$0.31138413525563579058<p/2<0.31138413525563872313$.

\section{A right-preconditioned contraction in the physical weight}\label{weighted}
We also give a right-preconditioned test directly in
$Z=L^2((0,\infty),w^2\dd x)$, $w^2=x^{-4}+(1+x^2)^{-3/20}$, with
norm $\norm{\cdot}_w$. The residual here is the actual transported
residual in this weight. This test uses the same continuous matrix
estimates, but neither the trial defect in \eqref{directed} nor the
linear correction in Section~\ref{recenter} as a residual estimate.
We include the transfer of the inverse because $Z$ does not control a
tail supremum, and the augmented space $W$ does not embed into $Z$.
The corresponding script is \code{weight_check.py}.

\subsection{A direct norm comparison}\label{weightflow}
On a panel $t\in[-1,1]$ put $h_p=\pi(r-l)/4$ and
$w_0=(1+x^2)^{-3/20}$. Compute $w_0$ from its center value and
\[
 \partial_t\log w_0=-\frac{3h_p L^2 S}{10 C(C^2+L^2 S^2)} .
\]
The integral for a real $q$ on that panel is
\[
 h_p\int_{-1}^1 \left[L^{-3}(Cq/S^2)^2+Lw_0(q/C)^2\right]\dd t.
\]
The endpoints of the transport are propagated directly. If $g(0)=1$,
$\partial_t\log g=(\lambda_i/a_i-1)D_\ell$ and $f$ is the source, then
\[
 T(1)=g(1)\left(\frac{T(-1)}{g(-1)}+
                \int_{-1}^1 f D_\ell/g\dd t\right).
\]
The full primitive is still used for the interior integral. In the
endpoint formula uncertainty in the incoming state is multiplied by the
endpoint ratio, which preserves damping on the long right tail.
For the two caps in \eqref{densecap} the squared $Z$ norm contributions
are nonnegative and bounded above, respectively, by (with $x_+=Ls_+$)
\begin{equation}\label{wcaps}
 14^2\left(\frac{e^3}{3L^3}+\frac{Le^7}{7}\right),\qquad
 A_+^2\left(\frac{x_+^{-3}}{3+2\beta}+
            \frac{x_+^{0.70}}{2\beta-0.70}\right).
\end{equation}
The second estimate uses $w_0\le x^{-0.30}$. The resulting two-sided
bounds from \code{WeightFlow} are
\begin{align}
 4.5830126239578\cdot10^{-8}&<\norm{V_0R}_w<4.5830126239873\cdot10^{-8},\nonumber\\
 2.12838850\cdot10^{-14}&<Y_0:=\norm{V^{(1)}R_1}_w<2.13166502\cdot10^{-14} .
 \label{denseY}
\end{align}
In particular $\norm{V_0R}_w/Y_0>2149968.4$. For these two-sided estimates
the signed interval bounds on squared integrals are retained, clipping
the lower endpoint at zero before summation where needed.

For $\Delta$ use the left estimate with coefficient $4$. At the right,
write $A_i=\sum_j(-1)^j b_{ij}$ for the alternating sum of the first
fractional family at center $i$. For that family the error after
subtracting $A_i(1-is)^{-\nu_i}$ from the complex sum is at most
$s^{-\alpha}\sum_j 2j|b_{ij}|/F$. All remaining terms of exponent
$\gamma$ contribute at most $s^{-\alpha}T^2|b| D(\gamma-\alpha)$ each,
where $D(\cdot)$ is as in Section~\ref{denseends}. Use also
\[
 s^\alpha\left|A_1(1-is)^{-\nu_1}-A_0(1-is)^{-\nu_0}\right|
 \le |A_1-A_0|+502|A_0|\,|\nu_1-\nu_0| .
\]
Indeed $\nu_i>0.622$ and $(\log s+2)s^{-0.002}\le502$ on this cap,
which bounds the derivative in the exponent. The routine
\code{leading_change} gives $|\Delta|\le 4.127\cdot10^{-7}s^{-0.62}$.
For $|q|\le B s^{-0.62}$ beyond $s\ge2^j$, $j\ge47$, we use
\begin{equation}\label{wfar}
 \int_{L2^j}^\infty w^2|q|^2\dd x\le
 \frac{1.001(L B)^2}{0.54\cdot 2^{\lfloor0.54j\rfloor}} .
\end{equation}
In fact $w^2\le1.001x^{-0.30}$ there and $L^{0.62}\le L$.
Taking $j=79$ gives, together with the panel and left integrals,
\begin{equation}\label{wdelta}
 3.93490926247\cdot10^{-8}<d_w:=\norm\Delta_w<3.93490926262\cdot10^{-8} .
\end{equation}

\subsection{Transport and product estimates in the weighted space}
The Schur comparison after \eqref{V} applies with multiplier
$\chi_w=\sqrt{x}\,w$ in $\dd\ell$. Put $t_w=x^4w_0$, $d_x=x^2/(1+x^2)$.
The exponent in the conjugated kernel is now
\[
 b_w=\lambda_i/a_i-1/2-R_w,\qquad
 R_w=-\partial_\ell\log w=\frac{2+0.15d_x t_w}{1+t_w} .
\]
Both $d_x$ and $t_w$ increase. Use the left value of $d_x$ and the right
value of $t_w$ for a lower bound on $R_w$. The left cap has
$b_w<-0.47$ since $R_w\ge2-2(Le)^4$ there. On the right cap $x>12$,
$R_w\ge0.15\cdot144/145$, so $b_w<-0.26$. For both transports the
forward and backward bounds are below $46.798$ and $28.352$ respectively,
with geometric means
\begin{equation}\label{wschur}
 \norm{V_0}_{Z\to Z}\le V_{w,0}<36.425157,\qquad
 \norm{V^{(1)}}_{Z\to Z}\le V_{w,1}<36.425156 .
\end{equation}
Uniqueness for the transport equation holds on $Z$ by the behavior at
zero as in \eqref{V}.

We use $c_f=2.021$, $c_h=0.89$. For $f\in Z$,
\begin{equation}\label{wembed}
 \ny f\le c_f\norm f_w,\qquad
 \kappa\int_0^\infty|f|\dd\ell\le c_h\norm f_w .
\end{equation}
The first follows by the comparison after \eqref{qcert}. For the second,
$\kappa^2\int_0^\infty x^{-2}w^{-2}\dd x\le
\kappa^2(1/3+1.12/0.7)<c_h^2$ by splitting at one. For $x\ge1$ the
logarithmic kernel gives
\begin{equation}\label{wU}
 |U[f](x)/x|\le2\norm f_w .
\end{equation}
In fact, writing $D(r)=\log|(1+r)/(1-r)|$ and $b=1.1$, the squared
dual norm times $\pi^2$ is bounded by
\[
 \int_0^\infty\frac{D(r)^2}{x w(xr)^2}\dd r
 \le 2\cdot1.3(b^2+2b+2)+1.12(2b)^2/0.7 <4\pi^2 .
\]
On $r\le2$ use $D(r)\le b-\log|1-r|$ and
$(1+x^2 r^2)^{3/20}/x\le 5^{3/20}<1.3$. Beyond two use
$D(r)\le 2b/r$ and the upper bound $1.12r^{0.30}$ for the weight factor.

For $s\le2s_*$ the computation of Lemma~\ref{gbound} actually bounds
$(0.07+P)/a$ by $G_0=2.38857$. For larger $s$ use \eqref{wU}. Thus
\begin{align*}
 \frac{\norm{g_f/\bv}_\infty}{\norm f_w}
 &\le\max\left(c_f G_0+\frac{c_h-0.07c_f}{0.15322},
                \frac{2c_h+2}{a_*}\right)<9.713\qquad(f\ne0),\\
 v_1/\bv&=1+G_{J\Delta}\ge1-G_0\norm\Delta_X>0.999999944 .
\end{align*}
For either center we may therefore use $10$ as product multiplier bound.
With $\Qo^{(1)}$ given by \eqref{Q} using $v_1,\lambda_1,V^{(1)}$,
and $\Qo^{(0)}=\Qo_0$, it follows that
\begin{equation}\label{wQ}
 \norm{\Qo^{(i)}(f,g)}_w\le Q_{w,i}\norm f_w\norm g_w,
 \qquad Q_{w,i}=10+d_* V_{w,i},\quad d_*=2c_h+0.606\cdot10 .
\end{equation}

\subsection{Transferring the old inverse}\label{winverse}
First $T_0=I+K_0J$ acts boundedly on $Z$. Indeed $B\in Z$;
$F_{f/d}$ in \eqref{Q} is $O(s^{5/2})\norm f_w$ at zero by
\eqref{pbound}, and $O(s^{-0.62})\norm f_w$ at infinity by
$p_{f/d}=\hh f-U[f]/x$ and \eqref{wU}. Use \eqref{wschur}.
We claim the inverse on $Z$ is again
$A_w=I-K_0 \Winv J$, where $\Winv$ is from \eqref{inversebounds}.
To justify that this expression maps into $Z$, let $\norm f_w\le1$,
$(h,y)=\Winv Jf$, $k=K_0(h,y)$ and $q=f-k$. Since $k\in X$, $Jq$ is
well defined by \eqref{wembed} and equals $(h,y)$ by multiplication.
In particular $q/d=y$ and $p_y=h-U[q]/x$. We have
\begin{align*}
 j_0&=\sqrt{c_f^2+c_h^2},\qquad \norm y_Y\le Y_b=C_y j_0,\qquad |h|\le H_b=C_h j_0,\\
 M(k)&\le M_b=M_DY_b+M_rH_b,\qquad
 S_\infty(k)\le S_b=S_DY_b+S_rH_b .
\end{align*}
The subscripts on $Y_b,H_b,M_b,S_b$ here indicate bounds throughout
this calculation at spectral parameter zero.

Let $s_d=\tan(15\pi/32)>2s_*$, $x_d=L s_d\in(12,13)$. For $s\ge s_d$
apply \eqref{wU} to $f$ and the logarithmic estimate in the proof of
Lemma~\ref{gbound} to $k$, using $\ny k\le c_f+Y_b$. This yields
\begin{equation}\label{wp}
 |p_y|\le P_b=H_b+2+0.275 C_0(c_f+Y_b)+1.1 M_b+S_b/2 <82.608 .
\end{equation}
Write $\norm{\cdot}_{w,+}$ for the norm restricted to $x\ge x_d$.
The routine \code{exterior} uses the $252$-panel partition, which has
this cut as a knot, and \eqref{wfar} with $j=47$ and coefficients
$0.7,4$. It gives
\begin{align*}
 a&\ge a_d>1.341724\quad(s\ge s_d),\quad \norm{o}_{w,+}<0.466339,\quad
 \norm{B}_{w,+}<0.768076,\\
 s_d&<10.15318,\qquad a(s_d)<1.341914,\qquad |o(s_d)|<0.147697 .
\end{align*}
In particular $\norm{F_y}_{w,+}\le F_b=P_b\norm o_{w,+}/a_d<28.712$.
Here $a(s_d)$ and $o(s_d)$ mean the evaluations at $x_d$.

Set $T=a(k-F_y)$. By \eqref{Q},
$\dot T=(\bl/a-1)T+\bl F_y+h B$. The function $k$ is continuous on
the open half-line by its integral formula. At the cut use
\[
 |T(s_d)|\le T_d=a(s_d)S_b+|o(s_d)|\sqrt{\pi s_d/12}\,Y_b<44.542 .
\]
On this tail, $\partial_\ell\log\chi_w<0.352$, $\chi_w(x_d)<2.5$ and
$\rho=1-0.352-\bl/a_d>0.19654$. Variation of constants for $\chi_w T$
uses $e^{-\rho\ell}$ on $\ell\ge0$, of norms $(2\rho)^{-1/2}$ in $L^2$
and $1/\rho$ in $L^1$. Thus by Young's inequality
\begin{align*}
 \norm q_{w,+}&\le 1+F_b+
 \frac{1}{a_d}\left(\frac{2.5 T_d}{\sqrt{2\rho}}
                   +\frac{\bl F_b+H_b\norm B_{w,+}}{\rho}\right)<231.622 .
\end{align*}
On $x\le x_d$ use $\norm q_{w,-}\le7.1\ny q\le7.1Y_b<234.234$ since
\[
 \frac{w^2\dd x}{\chi^2\dd\ell}\le
 \max\left(\frac{\pi}{4L^3},\frac{\pi\,13^{1.70}}{4L}\right)<7.1^2 .
\]
This proves $q\in Z$ with the sum of the two squared bounds controlling
its squared norm. The inverse identities now follow by the same
multiplication as in \eqref{lift}, giving, with the unrounded bounds,
\begin{equation}\label{wA}
 A_w=T_0^{-1}:Z\to Z,\qquad \norm{A_w}\le A_+^{\rm inv}<329.41465 .
\end{equation}

\subsection{Right preconditioning and identification}\label{wball}
On $Z$ set $S_1=I+\Qo_0(\Delta,\cdot)$ and
$L_1=\Qo_0(\Delta,\cdot)+\Qo_0(\cdot,\Delta)$. The divergence identities
give $\Do_0 S_1 f=\Do^{(1)}f$ in distributions for $f\in Z$, so
\[
 S_1 V^{(1)}=V_0,\qquad S_1\Qo^{(1)}=\Qo_0,\qquad
 S_1 T_1=T_0+L_1 ,
\]
where $T_1$ is the new transported linearization. Equivalently,
$T_1 f=f+F^{(1)}_{f/d}+V^{(1)}(\lambda_1 F^{(1)}_{f/d}+\hh f B_1)$,
$F^{(1)}_y=o_1p_y/a_1$. As at the old center this is bounded on $Z$:
use the left bounds for $o_1,B_1$, the right bounds of
Section~\ref{denseends} and \eqref{wU}.
Also $\norm{S_1-I}\le\varepsilon=Q_{w,0} d_w<0.000011631$ by \eqref{wQ},
so $S_1$ is invertible. The first two equalities follow by uniqueness
for $\Do_0$. For the third, applying $\Do_0$ to $T_0+L_1$ gives
$f\mapsto\Do^{(1)}f+(g_f o_1)'-2\hh f o_1$, precisely the derivative
of the slope-constrained equation at the new center.
Consequently $S_1(I-T_1A_w)=S_1-I-L_1 A_w$. For $e_1=A_w\xi$ the fixed
point equation on $Z$ becomes
\begin{equation}\label{wfixed}
 \xi=-V^{(1)}R_1+(I-T_1 A_w)\xi-\Qo^{(1)}(A_w\xi,A_w\xi).
\end{equation}
Put $a_I=A_+^{\rm inv}$. Using the upper bound on $d_w$ in $\varepsilon$
and denoting the computed upper bound on $Y_0$ by $Y_+$, the test is
\begin{align*}
 Z_1&=\varepsilon(1+2a_I)/(1-\varepsilon)<0.007674259,\\
 Z_2^{\rm raw}&=2Q_{w,1}<591.147,\qquad Z_2^{\rm eff}=a_I^2 Z_2^{\rm raw}<64147669,\\
 r_\xi&=2Y_+<4.26334\cdot10^{-14},\\
 Y_++(Z_1+Z_2^{\rm eff}r_\xi)r_\xi-r_\xi&<-2.098\cdot10^{-14},\\
 Z_1+2Z_2^{\rm eff}r_\xi&<0.00767973,\qquad
 \frac{(1-Z_1)^2}{4Y_+ Z_2^{\rm eff}}>180031.5792 .
\end{align*}
This convention uses a derivative bound also for the quadratic term;
the factor two in $Z_2^{\rm raw}$ is conservative. The last ratio is
the discriminant margin in $Z$ for the specified right preconditioner.
It differs from both margins in $X$. We obtain a solution with
$\norm{e_1}_w\le E_w=a_I r_\xi<1.40441\cdot10^{-11}$.

Finally multiply \eqref{wfixed} by $S_1$ after moving its linear term to
the left. This recovers \eqref{mixed} in $Z$. To see that the solution
belongs to the $X$ uniqueness ball, we need a tail supremum. For $f\in Z$,
\begin{align*}
 S_\infty(V_0 f)&\le V_s\norm f_w, & V_s&=(T_*c_f+c_h/\kappa)/a_*<5.171,\\
 S_\infty(K_0 J f)&\le K_s\norm f_w,& K_s&=S_Dc_f+S_rc_h<1.792 .
\end{align*}
For the first inequality use the bound at $s_*$ and the $L^1(\dd\ell)$
norm of the forcing in \eqref{V}, dropping the damping. In \eqref{mixed}
move the two direct products $G_{J(\Delta+e_1)}e_1$ to the left. Their
multiplier has modulus at most $10(d_w+E_w)<1$, so division almost
everywhere gives, without assuming boundedness in advance,
\begin{align*}
 S_\infty(e_1)&\le
 \frac{S_\infty(V_0R_1)+K_s E_w+10 E_w S_\infty(\Delta)
       +V_s d_* E_w(2d_w+E_w)}{1-10(d_w+E_w)}\\
 &<2.517\cdot10^{-11} .
\end{align*}
By \eqref{wembed}, $\norm{e_1}_X<1.78560\cdot10^{-10}$ and
$\norm{\Delta+e_1}_X<2.35861\cdot10^{-8}$. This proves the second
identification with Proposition~\ref{ball}, and the $Z$ estimate in
Theorem~\ref{main}. In particular the spectral analysis below can use
the original radius $r$ and the original matrix data.

\section{A second transport calculation by ODE residuals}\label{replay}
The check in \code{replay.py} shares the scalar enclosures of $C,S$,
the profiles, velocities and residuals, and the analytic cap constants.
It reads no transport state, integrating factor, quadrature result or
Schur bound. It checks overlap of all ten scalar enclosures at adjacent
edges of the $560$ panels. At the $253$ knots of the original partition
it also compares $C,S,o_1-\Delta,a,R$ with the old enclosures of
$C,S,o,a,R$. These consistency tests supplement the whole-panel bounds.

\paragraph{Transport.}
Use the affine coordinate $t\in[-1,1]$ and $h_p=\pi(r-l)/4$. Primes
here denote differentiation in $t$. The state
for $V^{(i)}F$, with $V^{(0)}=V_0$, satisfies
\begin{equation}\label{replayode}
 A T'=B T+f,\qquad A=a_i CS,\quad B=h_p(\lambda_i-a_i),\quad
 f=h_p a_i F .
\end{equation}
Use $(i,F)=(0,R),(1,R_1),(0,R_1)$. Given
$|T(-1)-m|\le r_{\rm in}$, construct a polynomial $q$ of degree at
most $35$ by coefficient matching at zero. The center value is proposed
using the values at $-1$ of two trial polynomials, one homogeneous with
center value one and one inhomogeneous with center value zero. Only the
following tests on the final $q$ are needed. Let
\[
 d_0=r_{\rm in}+|q(-1)-m|,\quad
 d_F=\frac{\sup|Aq'-Bq-f|}{\inf A},\qquad
 E_+\ge\exp\big[(\lambda_i/\inf a_i-1)\Delta\ell\big],\quad
 E_m=\max(1,E_+) .
\]
Here the infima are positive panel lower bounds and $\Delta\ell$ is the
log length. The variation of constants formula for $T-q$ gives
\begin{equation}\label{replaystep}
 \sup|T-q|\le E_m(d_0+2d_F),\qquad
 |T(1)-q(1)|\le E_+ d_0+2 E_m d_F .
\end{equation}
Indeed on a subinterval the log length lies between $0$ and
$\Delta\ell$, whereas the residual in $t$ acts for a length of at most
two. The second inequality carries the uncertainty to the next panel,
starting with $m=0$, $r_{\rm in}=4e^3$ on the first one. The first is
used in all integrals. No derivative of a scalar enclosure error is taken.

\paragraph{Weight and arithmetic.}
For $W_0=(1+x^2)^{-3/40}$ use
\[
 20 C(16C^2+25 S^2)W_0'=-75 h_p S W_0 .
\]
Enclose $W_0(0)$ by integer fortieth roots at the extreme center ratios
$S/C$ (three square roots and a fifth root). For this equation the
absolute coefficient after division by the leading factor is below
$1/2$ on each panel. Since the distance from zero is at most one and
$\exp(1/2)<2$, twice the sum of center error and normalized residual
bounds the uniform error in either direction. The two squares
for the weighted integral use the quotients $CT/(a_i S^2)$ and
$W_0 T/(a_i C)$, with factors $h_p/L^3$ and $L h_p$. The moment integral
uses $-(r-l)T/(2a_i CS)$. For $\Delta$ replace $T,a_i$ by $\Delta,1$.
Cap estimates use \eqref{densecap}, \eqref{wcaps} and
$2^{79}<s_+<x_+<2^{81}$, hence $x_+^{0.70}<2^{57}$.

The second implementation uses a denominator $2^{288}$, embedding the
scalar coefficients and errors exactly. Products keep every degree,
charging one last-place unit per rounded coefficient in addition to
the propagated input errors. Quotients use $36$ proposed coefficients
and a product residual divided by a positive lower bound. Integrals of
the even powers use both directed divisions. Machin's formula uses $72$
terms of each alternating series with its first omitted term. For the
log length use $2\operatorname{arctanh}((s_r-s_l)/(s_r+s_l))$ at edge
ratios, with $40$ terms: the argument is at most $1/4$ and the tail is
at most $2\cdot4^{-81}/(81(1-1/16))<2^{-160}$. Exponentials in
\eqref{replaystep} and the Schur test
use directed squaring with $N_e=2^{80}$ and $|x|<2$:
\[
 (1+x/N_e)^{N_e}\le e^x\le(1-x/N_e)^{-N_e} .
\]
For a negative constant majorant $b_+$ use the \emph{lower} exponential
at the upper length in $(e^{b_+\Delta\ell}-1)/b_+$, and the upper
exponential at the lower length for propagation of the incoming value.
For positive $b_+$ use the upper exponential at the upper length for
both; the zero case uses the length itself for the integral.

\paragraph{Results.}
The second calculation gives
\begin{align*}
 4.5830126239578\cdot10^{-8}&<\norm{V_0 R}_w<4.5830126240220\cdot10^{-8},\\
 2.1283887918\cdot10^{-14}&<Y_0<2.1316647199\cdot10^{-14},\\
 3.93490926247\cdot10^{-8}&<d_w<3.93490926321\cdot10^{-8} .
\end{align*}
It recovers both bounds in \eqref{wschur}. For $V_0R_1$ the bounds
on $\ny{\cdot},|h|,M,S_\infty$ are respectively
$6.723\cdot10^{-15},8.744\cdot10^{-16},1.099\cdot10^{-14},1.122\cdot10^{-14}$.
In \code{audit.py} we check that all two-sided enclosures of common
quantities intersect, including the signed moment of $\Delta$ with its
exact rational value. For $M,S_\infty$ only upper bounds are used. With
each set of transport results separately, rational arithmetic gives the
parameter endpoints in Theorem~\ref{main}, the two ball inclusions in
Sections~\ref{recenter} and~\ref{wball}, and the respective discriminant
margins above $3.8787\cdot10^{9}$ and $180031.5792$. Both checks use the
same verified old inverse and exterior estimates.

\section{Recovery of the profile and the CCF solution}\label{recovery}
Here we derive endpoint regularity, rather than imposing it on the entire
Banach space. We use two elementary local facts. If $f\in L^2_{\rm loc}$
has absolutely integrable tail for $\dd x/|x|$, the Hilbert transform
preserves $H^j_{\rm loc}$ regularity for nonnegative integers $j$: cut off
on a larger interval, use the Fourier multiplier on the localized part,
and differentiate the separated kernel on the rest. Also, on a symmetric
interval about zero (including $\RR$),
\begin{equation}\label{dilation}
 \Av_\gamma f(x)=\int_0^1 t^\gamma f(tx)\dd t,
 \qquad \norm{(\Av_\gamma f)^{(j)}}_2
 \le \frac{\norm{f^{(j)}}_2}{\Re\gamma+j+1/2}
 \quad (\Re\gamma>-1/2).
\end{equation}
This follows by Minkowski, scaling, and density. In particular
$U[f]/x=\Av_0 Hf$.

\paragraph{Sign and behaviour at the origin.}
Put $\Astar=v/x=a+\hh\eta+p_{\eta/d}$. This continuous even function is
bounded above and bounded away from zero. By \eqref{pbound},
\[
 \Astar=\lambda/2+O(|x|^{3/2})\quad(x\to0).
\]
On $x>0$, $(v\Om)'=\lambda\Om$ in distributions, so $v\Om$ is locally
absolutely continuous and solves a scalar homogeneous equation. The zero
solution is impossible: $-o$ has infinite $\ny{\cdot}$ norm because its
slope is nonzero. Solving the equation gives, with $k\ne0$,
\begin{equation}\label{origin}
 \Om(x)=\frac{kx}{\Astar(x)}\exp\left(\int_0^1
       [\lambda/\Astar(tx)-2]\frac{\dd t}{t}\right).
\end{equation}
The formula extends by oddness. The exponent is $O(|x|^{3/2})$. As
$(\Om-o)/x^2\in L^2$ near zero, $2k/\lambda=o'(0)<0$; this proves the
claimed slope and strict sign on the open half-line.

The quotient $\Om/v$ is bounded near zero by \eqref{origin}. Hence
$\Om'=(H\Om-1)\Om/v\in L^2_{\rm loc}$, including across zero by continuity.
If $\Om\in H^j_{\rm loc}$ for $j\ge1$, then $H\Om$ and
$\Astar=c-\Av_0 H\Om$ are in $H^j_{\rm loc}$. Put $b=\lambda/\Astar-2$.
This function vanishes at zero and is locally $1/2$-H\"older. The integral
$\int_0^1 b(tx)\dd t/t$ is locally bounded; its derivatives of orders
$i=1,\ldots,j$ are $\Av_{i-1} b^{(i)}$ in $L^2_{\rm loc}$, as follows also
by cutting off the lower integration limit and passing to the limit.
Thus $\Om/v=k\Astar^{-2}\exp(\int_0^1 b(tx)\dd t/t)$ is locally $H^j$.
The derivative equation and the one-dimensional Sobolev algebra property
give $\Om\in H^{j+1}_{\rm loc}$. This proves smoothness, including
$\eta=O(x^3)$ at zero, and identifies $H\eta(0)=\hh\eta$. Consequently
$c=2H\Om(0)-1$. Conversely any smooth solution in the stated ball has
the prescribed slope by integrability, hence this value of $c$ by the
linear term of \eqref{steady}, and satisfies \eqref{fixed}.

\paragraph{The far field.}
The profile is bounded and absolutely integrable for $\dd x/x$ on the
positive axis by Lemma~\ref{scalar}, the definition of $X$ and local
regularity. We claim $U[\Om]/x\to0$. In \eqref{logkernel}, off
$1/2<r<2$ change variables to $y=xr$ and use dominated convergence for
the bounded factor $rD(r)$, which tends to zero at fixed $y$.
In the middle interval truncate the logarithm at height $N$. The
truncated integral vanishes in the limit by the tail moment, and the
error is uniformly small as $N\to\infty$ by boundedness and logarithmic
integrability. Thus $\Astar\to c$. Integrating
\[
 \frac{\dd}{\dd\log x}\log|v\Om|=\lambda/\Astar
\]
first gives $|\Om(x)|=O(x^{-\gamma})$ for any $0<\gamma<p$.
The same bound holds for $|U[\Om]/x|$ by \eqref{logkernel} since
$\int_0^\infty D(r)r^{-\gamma}\dd r<\infty$. Now
$\lambda/\Astar-\lambda/c=O(x^{-\gamma})$ is integrable in $\dd x/x$,
so $x^{-\lambda/c}|v\Om|$ has a finite strictly positive limit. Repeating
the kernel bound with $\gamma=p$ and integrating the log derivative from
$x$ to infinity gives the asymptotic in Theorem~\ref{main}.

In particular $\Om\in L^2(\RR)$ since $p>1/2$. From
\begin{equation}\label{scaling}
 \scal=x\Om'=\Astar^{-1}(H\Om-1)\Om
\end{equation}
we get $\scal\in L^2$, hence $\Om\in H^1$ by local smoothness and division
by $x$ away from zero. If $\Om\in H^j$, $j\ge1$, then $\Astar-c\in H^j$
by \eqref{dilation} and $\Astar^{-1}-1/c\in H^j$ by smooth composition
on its range. Equation~\eqref{scaling} gives $\scal\in H^j$, and in turn
$\Om\in H^{j+1}$. Thus $\Om,\scal$ belong to every integer Sobolev space
of nonnegative order.

\paragraph{Integration to the scalar.}
The even primitive $\Theta$ is $O(|x|^{1-p})$ at infinity. Pairing the
two tails of its Hilbert integral gives locally uniform convergence there,
since the paired kernel is $O_x(|y|^{-2})$. Differentiating a symmetric
truncation in distributions gives $H\Om$ in the limit: the boundary terms
are $O(R^{-p})$ at truncation radius $R$. Oddness fixes the constant,
so $H\Theta=U[\Om]$. Integrating \eqref{steady} from zero yields
$v\Om=\lambda\Theta$. Substitution of the similarity ansatz and homogeneity
of $H$ prove the scalar equation and the gradient blow-up formula.

Since $2p>1$, the remainder $\Om(x)+A_\infty x^{-p}$ is integrable on
the positive half-line, both at infinity and at zero. Hence
$\Theta-\theta_T$ is bounded. Using $c(1-p)=\lambda$ gives the uniform
estimate in the theorem, even though neither scalar is bounded. More
precisely, for $1-p\le\beta\le1$ the homogeneous H\"older seminorm obeys
\[
 [\theta(\cdot,t)]_{\dot C^\beta}=(T-t)^{\lambda-c\beta}
 [\Theta]_{\dot C^\beta},\qquad 0<[\Theta]_{\dot C^\beta}<\infty.
\]
For short distances use boundedness of $\Om$; for longer distances use
evenness and integrate $|\Om(x)|\le C x^{-p}$ on the positive axis.
This gives a constant seminorm at $1-p$ and divergence above it.

\section{From the linearized equation to a bounded pencil}\label{pencil}
In similarity time $\tau_{\rm sim}=-\log(T-t)$ the derivative variable
$\omega$ defined by $\theta_x=(T-t)^{-1}\omega(x/(T-t)^c,\tau_{\rm sim})$
satisfies $\partial_{\tau_{\rm sim}}\omega=-\mathcal F(\omega,c)$.
Linearizing at fixed $c$ gives \eqref{generator}. In this section all
coefficients without bars in that equation are those of the solution
of Proposition~\ref{ball}.

\subsection{The operator and its symmetries}
The transport part $-v\partial_x$ is a closed densely defined generator
on $\Ha$ with the domain in \eqref{generator}. Indeed $v$ is odd, of at
most linear growth and has bounded first and second derivatives. Its
flow $\Phi_t$ is global. Composition with $\Phi_{-t}$ is a strongly
continuous group on $H^2$: on bounded time intervals the first derivatives
of the flow and its inverse and the second derivatives are bounded by
the differentiated flow equations, and one uses density of test functions.
Oddness is preserved. A strong derivative at zero must equal $-vf'$ in
distributions. Conversely if $vf'\in\Ha$, integrating $-vf'$ along the
flow gives the group difference as an integral in $\Ha$, hence the strong
derivative. The remaining terms in \eqref{generator} are bounded on $\Ha$
by the Sobolev algebra property and $U[f]\Om'=(\Av_0 Hf)\scal$.
The bounded perturbation theorem thus applies to $\Lo$.

Write $\rho(f)=f'(0)/\Om'(0)$ and $\Ha_0=\ker\rho\subset\Ha$.
Differentiating the identity $\mathcal F(\Om(b\,\cdot),c)=0$ at $b=1$
gives $\Lo\scal=0$. This differentiation is valid locally in distributions:
$x\Om'\in H^2$ gives differentiability of dilations of $\Om$ in $H^2$
by the same flow argument. Since $\scal\in\Ha$, the identity itself
gives $v\scal'\in\Ha$. Also $\Lo\Om=\Om+c\scal$, so $\Om+c\scal$ is
the time-translation mode at $1$. For $f\in D(\Lo)$ the derivative trace is
\[
 \rho(\Lo f)=2Hf(0)=2\hh f.
\]
Here the integral for $\hh f$ converges by oddness, $C^1$ regularity and
the $L^2$ tail. At zero $(vf')'=v'(0)f'(0)$ by the difference quotient;
the terms multiplying $f'(0)$ cancel because $v'(0)=H\Om(0)-1$.
Relative to $\Ha=\Ha_0\oplus\CC\scal$ the operator is therefore
\begin{equation}\label{triangle}
 \Lo=\begin{pmatrix}\Lo_*&0\\2h&0\end{pmatrix},\qquad
 \Lo_* f=\Lo f-2\hh f\scal,\qquad D(\Lo_*)=D(\Lo)\cap\Ha_0 .
\end{equation}
The scalar functional is bounded on $\Ha$. Thus $\Lo_*$ is closed;
its domain is dense in $\Ha_0$ by projecting the dense domain along $\scal$.
Also $\Ha_0$ embeds continuously in $X$. Near zero use
$f(x)/x^2=\int_0^1(1-t)f''(tx)\dd t$ and \eqref{dilation}; elsewhere
use Cauchy--Schwarz for the moment and Sobolev embedding for the supremum.

\subsection{A regularity and range lemma}
From now on put $b=\sct=73/200$, $z=\bl-b$, $V=V_b$, $K=K_b$,
$\Ko=JK$, $t=\sigma-b$ and $g=0.006$. The letter $t$ here denotes the
spectral shift, not the local panel variable or physical time. Define
on $X$
\begin{equation}\label{truepencil}
 E f=\Qo_b(\eta,f)+\Qo_b(f,\eta),\qquad
 \Ta(t)=I+KJ+E+tV.
\end{equation}
This is an affine pencil about the \emph{exact} profile. By \eqref{Q}
and the divergence identities, for $f\in X$,
\begin{equation}\label{dpencil}
 \Do_b\Ta(t)f=(vf)'-(\lambda-\sigma)f+\mathcal N f,
 \qquad \mathcal N f=(g_f\Om)'-2\hh f\Om.
\end{equation}
On $D(\Lo_*)$ the right side is $(\sigma-\Lo_*)f$. In particular the
$tV$ term is exact, with no freezing of the coefficient of $f'$.

\begin{lemma}\label{regular}
For $|t|\le g$ and $r_0\in\Ha_0$, the solutions in $X$ of
$\Ta(t)f=V r_0$ are precisely the solutions in $D(\Lo_*)$ of
$(\sigma-\Lo_*)f=r_0$. For $r_0=0$ such solutions are smooth.
\end{lemma}
\begin{proof}
Equation~\eqref{dpencil} with right side $r_0$ is equivalent to the
bounded equation in $X$ by uniqueness for $\Do_b$ after \eqref{V}.
It remains to prove regularity of an $X$ solution. Write
\begin{align*}
 \mathcal N f&=\hh f(\scal-\Om)+(\hh f-Hf)\Om+p_{f/d}\scal,\\
 vf'+(1-H\Om+\sigma)f&=r_0-\mathcal N f,\qquad
 p_{f/d}=\hh f-\Av_0 Hf .
\end{align*}
All terms are initially locally $L^2$ except possibly the derivative;
these identities hold on the open half-lines. Let
$\gamma=(1-H\Om+\sigma)/\Astar$, $\gamma_0=2\sigma/\lambda-1$.
Here $\gamma(0)=\gamma_0$ and $\Re\gamma_0>0$. Locally put
\[
 b_f=\frac{r_0-\mathcal N f}{v}-\frac{\gamma-\gamma_0}{x}f.
\]
This even function is locally $L^2$: each ratio of a smooth odd
coefficient in $\mathcal N$ to $v$ is smooth across zero, and
$r_0/x=\Av_0 r_0'\in H^1$. Integration of $f'+\gamma_0 f/x=b_f$ gives
\begin{equation}\label{hardyres}
 f/x=\Av_{\gamma_0}b_f.
\end{equation}
Indeed the particular solution divided by $x$ is locally $L^2$ by
\eqref{dilation}, as is $f/x$ by $f\in X$. A nonzero multiple of
$x^{-\gamma_0-1}$ is excluded. Extend by parity. Now $f'$ is locally
$L^2$ on the two sides up to zero; the traces vanish since $f/x$ is
locally $L^2$. This gives $f\in H^1_{\rm loc}$. The local Hilbert
transform property, \eqref{dilation} and the formula for $b_f$ imply
$b_f\in H^1_{\rm loc}$. Using \eqref{hardyres} once more gives
$f\in H^2_{\rm loc}$, with $f'(0)=0$ because $f/x^2$ is locally $L^2$.
For $r_0=0$ the argument iterates to every order.

The $X$ norm need not control the unweighted $L^2$ tail. To recover it, set
$F=\Astar f+(g_f/x)\Om$ and use \eqref{dpencil} in log coordinates:
\[
 \dot F=\left(\frac{\lambda-\sigma}{\Astar}-1\right)F+r_0+
 \left(2\hh f-(\lambda-\sigma)\frac{g_f}{v}\right)\Om .
\]
The inhomogeneity belongs to $L^2(\dd x)$ by Lemma~\ref{gbound} and
Proposition~\ref{ball}. The real part of the coefficient tends to
$-(1+\Re\sigma)/c<-1/2$. Therefore $\sqrt{x}F\in L^2(\dd\ell)$ on the
right tail: its equation has strictly negative real part bounded away
from zero and $L^2(\dd\ell)$ forcing, so variation of constants is
dominated by convolution with a decaying exponential plus a decaying
initial term. As $g_f/x$ is bounded, this yields $f\in L^2(\RR)$.
For $j=0,1$, if $f\in H^j$, then $\mathcal N f\in H^j$ and
\[
 xf'=\Astar^{-1}\{r_0-\mathcal N f-(1-H\Om+\sigma)f\}\in H^j.
\]
Using the local result on a compact interval and dividing by $x$ outside
it yields $f\in H^{j+1}$. At $j=2$ the equation gives $vf'\in H^2$,
as required. For the homogeneous equation the global argument also iterates.
\end{proof}

\section{The bordered inverse and its adjoint}\label{border}
\subsection{Extending the transport to the augmented space}
For $f\in X$, integration of \eqref{V} gives $\hh f=h[(a-z)Vf]$.
Indeed $T$ vanishes at the left by the squared-row bound divided by
$\chi$, and at the right by uniform damping and $L^1(\dd\ell)$ forcing.
Since $\bc-z=1+b$, define for independent $(h,y)\in W$
\begin{equation}\label{vhat}
 \whV(h,y)=\left(\frac{h+h[(\bc-a)V(d y)]}{1+b},\ \frac{V(d y)}d\right),
 \qquad \whV J=JV.
\end{equation}
Here $h[\cdot]$ denotes the moment even when the first coordinate is also
called $h$. This extension is bounded: the moment of $(\bc-a)q$ has norm
at most $C_V\ny q$ where
\[
 C_V^2=\pi^{-1}\int_0^\infty(\bc-a)^2 d(s)\dd s .
\]
The routine \code{transported} bounds $C_V<1.30776$. Its panel integrand
against $2\dd u$ is $((\bc-a)s)^2/4$. The left cap is at most $s_L^3$.
For the right cap use $|\bc-a|\le C_U s^{-0.62}$ with the sharper
coefficient obtained from the antiderivative in Section~\ref{input}:
\begin{equation}\label{cu}
 C_U=2\left(\abs{\sum_j(-1)^j b_{1,j}}+2^{-47}\sum_j 2j|b_{1,j}|
       +2^{-29}\sum_{q>1,j}|b_{q,j}|\right).
\end{equation}
The first subscript on the primitive coefficients names the family.
The estimate follows by the phase bound in Lemma~\ref{scalar} and
$|1-is|/s\le2$. Thus the right cap is at most
$C_U^2/(0.24\pi\,2^{11})$.

\subsection{Finite proposal and continuous right defect}
All borders and trial vectors described next are real and their rows act
complex linearly. The file \code{vector.json} gives the integer vectors
\code{force}, \code{ell}, \code{w0}, \code{adjoint} and scalar \code{alpha0}
in units of $2^{-56}$. Interpret the first coordinate as a scalar and the
remaining 64 as sine coefficients. With the synthesis $S_0$ of
Section~\ref{trace}, set $\frf=S_0 F_0$ and $\frl=L_0 S_0^*$, where
$F_0,L_0$ are the first two vectors (column and row). The unperturbed
bordered operator on $W\oplus_2\CC$ and its finite approximation are
\[
 \Bo_0=\begin{pmatrix}I+\Ko&\frf\\\frl&0\end{pmatrix},\qquad
 B_a=\begin{pmatrix}I+\widetilde S^*\widetilde K&F_0\\L_0&0\end{pmatrix}.
\]
The near-singular unbordered finite matrix is used only to propose borders.
The routine \code{bordered} forms a dyadic candidate $A_B$ for $B_a^{-1}$,
proves it nonsingular by integer elimination and extends it by the identity
on the complementary sine space. Write $U_0$ for its first 65 rows,
$a_B$ for its last row, $e_*$ for the last unit vector, and
$D_B=U_0+F_0 a_B-[I\ 0]$. Then the low-input defect is bounded by
\begin{equation}\label{bordraw}
 R_B=\norm{\begin{pmatrix}\widetilde S D_B+\widetilde K U_0\\
                        L_0 U_0-e_*^*\end{pmatrix}}_F
        +\rho_S\norm{D_B}_F+\rho_K\norm{U_0}_F .
\end{equation}
This is the synthesis-coordinate residual of $\Bo_0 A_B-I$ including
the entire orthogonal output. For high input use $e_H$ from \eqref{high};
the border row vanishes on that input. With
$Z_B=(R_B^2+e_H^2)^{1/2}$, write
$a_B^+=\max(1,\norm{A_B^*A_B}_F^{1/2})$. The results are
\begin{align*}
 Z_B&<0.396138,\quad a_B^+<4.04209,\qquad
 \norm{\Bo_0^{-1}}\le B_I=a_B^+/(1-Z_B)<6.69373,\\
 \norm{\op{row}_h\Bo_0^{-1}}&\le B_h=\norm{\op{row}_h A_B}_2/(1-Z_B)<1.37690 .
\end{align*}
Here $\op{row}_h$ selects the first component of $W$. Let the last column
and row of the extended candidate be $(w_0,\alpha_0)$ and
$(\frj,\alpha_0)$, respectively. Restricting \eqref{bordraw} to its last
column gives
\begin{equation}\label{last}
 \norm{\Bo_0(w_0,\alpha_0)-e_*}\le R_*<0.000331315,
 \quad \norm{w_0}_W\le1,\quad 0.00009756<\alpha_0<0.000097562 .
\end{equation}
For the row defect $\frd=(\frj,\alpha_0)\Bo_0-e_*^*$ the restriction to
$S_0\CC^{65}\oplus\CC$ satisfies
\begin{equation}\label{lowdual}
 \norm{\frd_{\rm low}}\le D_{\rm lo}:=\norm{a_B B_a-e_*^*}_2+
 \norm{\frj}(\rho_K+\rho_S\norm{\widetilde K}_F)<2.733\cdot10^{-8} .
\end{equation}

\subsection{A continuous backward calculation}
To count zeros we need a more accurate bound on the full row defect
than multiplying $e_H$ by the row norm. Write $\frj=(j_h,j_y)$ and
$\frl=(l_h,l_y)$ using real Hilbert representatives. Put
$G_j=(m/d)j_y$, $b_0=z/a-1$. Define backward solutions
\begin{align}
 P(\ell)&=\int_\ell^\infty e^{\int_\ell^q b_0(k)\dd k}
 \left(G_j-\frac{\kappa j_h(\bc-a)}{1+b}\right)(q)\frac{\dd q}{a(q)},\nonumber\\
 X_1(\ell)&=s\int_\ell^\infty\frac{o(q)}{a(q)}
 \left[G_j(q)-\kappa j_h+z\left(P(q)-\frac{\kappa j_h}{1+b}\right)\right]
 \frac{\dd q}{e^q}.\label{backward}
\end{align}
Then $\frj\whV$ is represented by $(j_h/(1+b),dP/m)$. Indeed, exchange
the integrals in \eqref{V} and \eqref{vhat}. Applying this identity to
$F_y$ gives the bracket in \eqref{backward} for $\frj J(F_y+zV F_y)$;
exchanging once more in the primitive defining $p_y$ gives the second
line. These exchanges can first be made for compactly supported test
inputs in the respective unrestricted input spaces, and then extended
by the bounds below and density. In particular, setting $u_X=dX_1/m$,
the squared norm of the sine part of $\frd$ is
\begin{equation}\label{dualproj}
 \norm{u_X+\mathcal C(j_y+\alpha_0 l_y)}_Y^2
             -\tfrac12\left(\int_0^1 u_X\,2\dd u\right)^2.
\end{equation}
This is orthogonal projection off the constant cosine, of squared norm
two. Add $D_{\rm lo}^2$ to bound also the independent scalar and the last
component. Omitting the projection in \eqref{dualproj} would lose accuracy.

For clarity, here are the caps used in \code{adjoint}. Put
$A_j=\sum_{k=1}^{64}2k |(j_y)_k|$, so
$|j_y|\le A_j\min(s,1/s)$. On $s\ge s_R$, $m/d=2\kappa/s$ and
\begin{align*}
 |P|&\le P_F s^{-0.62},\qquad
 P_F=\frac{2\kappa A_j 2^{-47}+\kappa |j_h| C_U/(1+b)}{1.60(0.60+0.62)},\\
 |X_1|&\le X_F s^{-0.62},\qquad
 X_F=\frac{0.7}{1.60\cdot1.62}
 \left(\frac{2\kappa A_j}{s_R^2}+\kappa|j_h|\left(1+\frac z{1+b}\right)
                +zP_F2^{-29}\right).
\end{align*}
These follow by direct integration with $b_0\le-0.60$. For either
coefficient the $Y$-norm multiplier for the corresponding $d/m$-weighted
tail is at most $\sqrt{\pi/(4\cdot0.24\cdot2^{11})}$ since
$(d/m)^2 2\dd u=\pi d\dd s/4$. On $s\le s_L$, $b_0<-0.19$; put
\begin{align*}
 P_L&=\max\left(|P(s_L)|,\frac{2\kappa A_j+2\kappa |j_h|/(1+b)}{0.057}\right),\\
 X_L&=\max\left(|X_1(s_L)|,\frac{s_L}{0.30}\left(2\kappa A_j+\kappa |j_h|
                       +z(P_L+\kappa |j_h|/(1+b))\right)\right).
\end{align*}
Backward comparison gives $|P|\le P_L$, $|X_1|\le X_L$ there, with
$Y$ multiplier at most $s_L\sqrt{2s_L}$. For each cap the norm of the
constant one is bounded by $\sqrt{2s_L}$ or $\sqrt{2/s_R}$, respectively.
Use these with Cauchy--Schwarz for the mean, the cosine polynomial and
the pairing with $w_0$. On each finite panel multiply $P$ by the local
factor $E$ of \eqref{states} and divide $X_1$ by $s$; the two recurrences
then use primitives from the right edge, in that order.

The verified bounds, using the same row throughout, are
\begin{align}
 \norm{\frd}&\le D_*<0.000323694,\qquad
 \norm{\frj\whV}\le D_V<1.228354,\nonumber\\
 P_*&=\frj\whV w_0\in[0.3901992203,0.3901992215].\label{pairing}
\end{align}
In particular positivity of the pairing is obtained by interval integration,
not an assumption on transversality.

\section{Counting characteristic values for the true profile}\label{disk}
\subsection{Analytic reduction}
For $|t|\le g$ set $\Pa(t)=I+E+tV$ on $X$. We give all bounds needed
to justify the inverses in the following construction. For the nonlinear
perturbation \eqref{truepencil}, the ball radius $r=3\cdot10^{-8}$ and
\eqref{qbounds} at $b=0.365$ give
\begin{align*}
 \norm E&\le E_X=2r Q_X,\quad \norm{JE}\le E_J=2r\sqrt{Q_Y^2+Q_h^2},\\
 \norm{\frj JE}&\le E_j=2r(\norm{j_y}_Y Q_Y+|j_h|Q_h).
\end{align*}
Write $V_M=(\kappa T_*+b_m)/\delta$, $V_S=\max(T_*/a_*,b_s/\delta)$.
From \eqref{tailV}, \eqref{MV}, \eqref{vhat},
\begin{align*}
 \norm V_{X\to X}&\le V_X=\mathfrak b(V_Y,M_V+b_m/\delta,V_M,V_S),\\
 \norm{\whV}_{W\to W}&\le V_W=\sqrt{V_Y^2+((1+C_V V_Y)/(1+b))^2}.
\end{align*}
To bound $T_V\ge\norm{\whV w_0}$ use the latter expression with $1$
in the numerator replaced by $|w_{0,h}|$ and $V_Y$ in both places by
the directly computed $\ny{V(d w_{0,y})}<1.601625$ from \code{transported}.
For $K:W\to X$, use \eqref{massKS} and
\begin{align*}
 C_J&=\sqrt{(\norm{\widetilde K}_F+\rho_K)^2+e_H^2}\ge\norm{JK},\\
 C_m&=\sqrt{(\sqrt{h_2}+T_h)^2+(|k_r|+T_{r,h})^2},\qquad
 k_r=-\kappa\int_0^{s_R}r_b\dd\ell,\\
 K_X&=\mathfrak b(C_J,C_m,\sqrt{M_D^2+M_r^2},\sqrt{S_D^2+S_r^2})\ge\norm K.
\end{align*}
The two terms of $C_m$ cover the cosine input and the separate scalar
input. The numerical upper bounds used in \code{rouche} include
\begin{center}
\begin{tabular}{ccccccc}
\toprule $V_X$&$V_W$&$T_V$&$K_X$&$E_X$&$E_J$&$E_j$\\\midrule
53.793&10.343&2.248&18.788&$8\cdot10^{-6}$&$7.167\cdot10^{-7}$&$4.479\cdot10^{-7}$\\\bottomrule
\end{tabular}
\end{center}
Thus $e_X=E_X+gV_X<0.323$, $gV_W<1$. Both $\Pa(t)$ and
$I+t\whV$ are invertible with analytic inverses on a neighborhood of the
closed disk. Set
\begin{align}
 \phi_t(w)&=-\Pa(t)^{-1}K w,\qquad
 \norm{\phi_t(w)}_X\le C_X\norm w_W,\quad C_X=K_X/(1-e_X)<27.742,\nonumber\\
 C(t)w&=(I+t\whV)(w-J\phi_t(w))\nonumber\\
       &=(I+\Ko)w+t\whV w+JE\phi_t(w).\label{schur}
\end{align}
The last equality uses \eqref{vhat}; in particular the factor $t$ acts on
the augmented vector, not on an uncontrolled physical lift. If $C(t)w=0$
then $w=J\phi_t(w)$ and $\Ta(t)\phi_t(w)=0$. Conversely each solution
$\Ta(t)f=0$ gives $w=Jf$ with $\phi_t(w)=f$. When $C(t)$ is invertible,
direct multiplication yields
\begin{equation}\label{tinverse}
 \Ta(t)^{-1}=\Pa(t)^{-1}-\Pa(t)^{-1}K C(t)^{-1}(I+t\whV)J\Pa(t)^{-1} .
\end{equation}

\subsection{One simple zero}
Replace $I+\Ko$ in $\Bo_0$ by $C(t)$ to obtain $\Bo(t)$; in general
$\Bo(0)\ne\Bo_0$ because of $E$. The perturbation test is
\[
 q_B=B_I(g V_W+E_J C_X)<0.416.
\]
Consequently the bordered solve
$(w(t),\alpha(t))=\Bo(t)^{-1}e_*$ is analytic throughout a neighborhood
of the disk. By \eqref{last} and \eqref{schur},
\begin{equation}\label{Rzero}
 \norm{(w(t),\alpha(t))-(w_0,\alpha_0)}\le
 R_0=\frac{B_I(R_*+gT_V+E_J C_X\norm{w_0})}{1-q_B}<0.158459.
\end{equation}
Apply the approximate last row $(\frj,\alpha_0)$ to this system. The
exact scalar identity is
\begin{equation}\label{alpha}
 \alpha(t)=\alpha_0-t\frj\whV w(t)-\frj JE\phi_t(w(t))-
             \frd(w(t),\alpha(t)).
\end{equation}
The comparison function $\alpha_0-tP_*$ has one simple zero inside.
On $|t|=g$ the code verifies
\begin{align*}
 \abs{\alpha(t)-(\alpha_0-tP_*)}
 &\le D_{\rm lo}\norm{(w_0,\alpha_0)}+(D_*+g D_V)R_0
      +E_j C_X(\norm{w_0}+R_0)\\
 &<0.001234<0.002243<gP_*-|\alpha_0|\le|\alpha_0-tP_*|.
\end{align*}
Rouch\'e's theorem gives exactly one zero counted with multiplicity, none
on the boundary. It is real by conjugation symmetry.

To see why this count suffices, write
$\Bo(t)^{-1}=\left(\begin{smallmatrix}A(t)&w(t)\\ l(t)&\alpha(t)\end{smallmatrix}\right)$.
Off the zero the inverse of $C(t)$ is
$A(t)-w(t)\alpha(t)^{-1}l(t)$, as is seen by solving with the last
unknown set to zero. At the zero, $C(t)w(t)=0$ and $\frl w(t)=1$;
any kernel element annihilated by $\frl$ would contradict injectivity of
$\Bo(t)$. This proves one-dimensionality and, by \eqref{tinverse}, at
most a simple pole of $\Ta(t)^{-1}$ with residue of rank at most one.

\subsection{Passage to the Sobolev spectrum}
Let $i:\Ha_0\to X$ denote inclusion. Off the zero, Lemma~\ref{regular}
gives bijectivity of $\sigma-\Lo_*$ and
\begin{equation}\label{resolvent}
 i(\sigma-\Lo_*)^{-1}=\Ta(t)^{-1}V i .
\end{equation}
The left resolvent before inclusion is bounded by closedness and the
closed graph theorem. Thus there is no residual or continuous spectrum
elsewhere in this disk. At the zero the nonzero solution
$f=\phi_t(w(t))$ belongs to $D(\Lo_*)$ by the same lemma. In the
operator-valued Laurent expansion of the resolvent on $\Ha_0$, all
coefficients of degrees below $-1$ vanish after applying $i$, hence vanish
by injectivity. Indeed, $i$ is bounded and can be taken inside the
contour integrals for the coefficients in \eqref{resolvent}. Likewise
the residue has rank at most one, and is nonzero: if $\sigma_{\rm eig}$
denotes the eigenvalue then $(\sigma-\Lo_*)^{-1}f=f/(\sigma-\sigma_{\rm eig})$.
This residue is the Riesz projection. Its rank proves algebraic simplicity
without assuming that $i$ has a bounded inverse on its image. By
\eqref{triangle} the full resolvent for $\sigma\ne0$ is
\[
 \begin{pmatrix}
  (\sigma-\Lo_*)^{-1}&0\\
  2\sigma^{-1}h(\sigma-\Lo_*)^{-1}&\sigma^{-1}
 \end{pmatrix}.
\]
Thus the pole still has order and residue rank one. A fixed-coordinate mode is
\begin{equation}\label{fixedmode}
 \psi=f+\frac{2\hh f}{\sigma}\scal,\qquad \Lo\psi=\sigma\psi.
\end{equation}
In particular $e^{\sigma\tau_{\rm sim}}\psi$ grows in the derivative
linearization. Its class in the quotient by the two symmetry modes is
nonzero because their eigenvalues are $0,1$. This gives at least one
unstable direction on that quotient. The count here is local in the
spectral parameter.

\subsection{A quantitative exclusion test}\label{exclude}
As a check on the sensitivity to a proposed growth rate near the left
edge of the disk, let $0.359\le\sigma\le0.35922$ be real. Then
\begin{equation}\label{reject}
 \norm{J f}_W\le 1800\norm{\Ta(t) f}_X\qquad(f\in X).
\end{equation}
Indeed the error estimate for the comparison function holds throughout
the disk, by the same bounds or the maximum principle. By \eqref{last}
and \eqref{pairing},
\[
 |\alpha(t)|>0.00009756+0.00578\cdot0.3901992203-0.001234>0.001118 .
\]
Write $B_+=B_I/(1-q_B)<11.47$. The last row of the inverse differs from
$(\frj,\alpha_0)$ by at most $B_+(D_*+gD_V+E_j C_X)$: multiply the
trial row defect at $t$ on the right by $\Bo(t)^{-1}$. As $\norm{\frj}<
1.00001$ from the recorded row, $\norm{l(t)}<1.09$. Consequently
\[
 \norm{C(t)^{-1}}<11.47+1.158459\cdot1.09/0.001118<1142 .
\]
Now $C(t)J=(I+t\whV)J\Pa(t)^{-1}\Ta(t)$ by \eqref{schur}, and
$1142(1+g V_W)\sqrt{1+b_h^2}/(1-e_X)<1800$. This proves \eqref{reject}.
For instance, a slope-fixed trial in $D(\Lo_*)$ with $\norm{J f}_W=1$
at $\sigma=0.35921$ must have
$\norm{(\sigma-\Lo_*)f}_X>10^{-5}$ by $\Ta(t)f=V(\sigma-\Lo_*)f$ and
$V_X<53.793$. This test concerns the continuous residual in the indicated
norm; a finite matrix residual can be much smaller.

\section{Enclosure of the normalized eigenpair}\label{mode}
Let $t$ now be the real zero, $w=Jf$, $\frl w=1$. We record the two
refinements in the verifier. They use inequalities for a solution already
known to exist, so do not require numerical root iteration to converge.

\paragraph{First refinement.}
Start with $t\in I=[-g,g]$, $R=R_h=R_0$ bounding $\norm{w-w_0}$ and
$|w_h-w_{0,h}|$. Write $u=\sup_{t\in I}|t|$, $w_+=\norm{w_0}+R$,
$h_+=|w_{0,h}|+R_h$. At a zero $f=-K w-Ef-tVf$, so
\begin{align}
 \norm f_X\le X_+&=\max\left(w_+,\frac{h_+}{b_h},
    \frac{M_D w_++M_r h_+}{b_m-u V_M-2r Q_M},
    \frac{S_D w_++S_r h_+}{b_s-u V_S-2r Q_S}\right).\label{xplus}
\end{align}
Indeed if a tail component attains the maximum in the norm, move its
terms proportional to $\norm f_X$ to the left; both denominators are
checked positive. For $a\ge0$ denote $[-a,a]$ by $[a]_{\pm}$. By
\eqref{alpha}, intersect $I$ with
\[
 \frac{\alpha_0+[D_{\rm lo}\norm{w_0}+D_* R+E_j X_+]_{\pm}}
      {P_*+[D_V R]_{\pm}}.
\]
The denominator is strictly positive. With the updated $u$ set
$\Delta=R_*+u(T_V+V_W R)+E_J X_+$. Applying $\Bo_0^{-1}$ to the
difference between the true and trial bordered systems allows the updates
$R\gets\min(R,B_I\Delta)$, $R_h\gets\min(R_h,B_h\Delta)$.
After 14 passes, \code{rouche} gives
\[
 0.36523888<\sigma<0.36526163,\quad R<0.006273,\quad
 R_h<0.001291,\quad \norm f_X<1.006273 .
\]

\paragraph{A second trial on 192 sines.}
Divide \code{TRIAL_MODE} by $2^{96}$. The first entry is $t_a$, followed
by the scalar and the sine coefficients of $w_a$. Put
\begin{align*}
 r_a&=\big((I+\Ko+t_a\whV)w_a,\ \frl w_a-1\big),\\
 d_a&=(\frj,\alpha_0)r_a,\qquad p_a=\frj\whV w_a,\qquad
 T_a=T_V+V_W\norm{w_a-w_0}.
\end{align*}
Here $w_a$ need not be in $JX$. For $w_a=(h_a,y_a)$, the moment of
$d y_a$ is $h_y=\sum_k(-1)^k(y_a)_k$ by \eqref{hilbert}. The first
coordinate of $\whV w_a$ is therefore $h[V(d y_a)]+(h_a-h_y)/(1+b)$.
This scalar correction is included in \code{mode_defect}. Integrating
the full residual and the two pairings directly gives
\begin{align*}
 \norm{r_a}&<4.252\cdot10^{-5},\qquad |d_a|<7.267\cdot10^{-11},\\
 0.3902739973&<p_a<0.3902739977,\qquad T_a<2.25152 .
\end{align*}
Reinitialize $R$ to the preceding error plus $\norm{w_a-w_0}$ and
$R_h=R$. Both errors now refer to $w_a$. Keep the bound $X_+$ already
obtained. Subtracting the two bordered equations and applying their
trial last row gives
\[
 0=d_a+(t-t_a)p_a+\frd(w-w_a,0)+t\frj\whV(w-w_a)+\frj JE f .
\]
Thus intersect $I$ with
\[
 t_a-\frac{d_a+[(D_*+uD_V)R+E_j X_+]_{\pm}}{p_a}.
\]
Use the same minimum updates with the new
$\Delta=\norm{r_a}+E_J X_++uV_W R+\sup_{t\in I}|t-t_a|T_a$.
Ten passes of \code{mode} yield
\begin{align}
 0.36524829&<\sigma<0.36525165,& \norm{Jf-w_a}_W&<0.00032020,\nonumber\\
 0.05785169&<\hh f<0.05798342,& |\hh f-h_a|&<0.000065865,\nonumber\\
 0.31677&<2\hh f/\sigma<0.31751 .\label{finalmode}
\end{align}
Thus \eqref{fixedmode} specifies the fixed-coordinate eigenvector by
its slope-zero component and the coefficient of the exact scaling mode.
The $W$ error applies to the slope-zero component; $\scal$ itself has
nonzero slope.

\subsection{A finite approximation in fixed coordinates}\label{physicalmode}
We give a bound for the mode itself, including the error in the scaling
function. Here $\norm g_Y$ means $\norm g_{L^2(2\dd u)}$ with no division
by $d$, whereas $\ny g=\norm{g/d}_Y$. Set
\[
 k=2\hh f/\sigma,\qquad k_a=0.31714,\qquad
 \psi_a=d y_a+k_a\dot o .
\]
This uses only the explicit data of Section~\ref{input} and the last
192 entries of \code{TRIAL_MODE}. We use the supplemental calculation
\code{lift_mode.py} after the seven stages of \code{verify_n1.py}.

First put $h_\eta=\hh\eta$, $y_\eta=\eta/d$, $a_{\min}=0.15322\,v_0$,
$v_0=0.9999999283$. Thus $\Astar\ge a_{\min}$ and $|h_\eta|\le b_h r$.
Subtract the integrated profile equations, using $\Av_0$ of \eqref{dilation}:
\[
 \Astar\eta=\lambda \Av_0\eta+2h_\eta \Av_0 o-\Av_0 R-(g_\eta/x)o .
\]
For $s\le s_*$, $|\Av_0\eta|\le P(s)r\le1.17r$ by the same evaluation
bound as in \eqref{pbound}. On the tail $|\eta|\le r$ by definition.
Consequently
\begin{align*}
 \norm\eta_\infty&\le\max\left\{r,
 \frac{0.606\cdot1.17r+2b_h r\cdot1.599+1.9\cdot10^{-8}}{a_{\min}}
 +\frac{G r\cdot1.599}{v_0}\right\}\\
 &<4.3\cdot10^{-7},\qquad \norm\Om_\infty<1.6.
\end{align*}
The differentiated equation has the useful cancellation
\begin{equation}\label{diffeta}
 \Astar\dot\eta=(Ho-1+h_\eta)\eta-d(\mathcal C y_\eta)\Om
                -h_\eta B-p_{y_\eta}\dot o-R .
\end{equation}
In particular the moment term multiplying the nonzero slope of $o$ has
combined with $-h_\eta\dot o$ to give $-h_\eta B$.

The following are direct enclosures from \code{profiles} in the supplement:
\begin{align*}
 \norm{Ho-1}_\infty&\le2,&\ny B&<4.003,&\ny{P\dot o}&<1.559,\\
 \ny R&<1.287\cdot10^{-8},&\norm{\dot o}_Y&<1.932,&
 \norm{\psi_a}_Y&>0.18917411 .
\end{align*}
On each finite panel integrate the squares, bounding $P^2$ by the minimum
of the two explicit majorants in \eqref{pbound} at the right edge.
For the two caps use $e=2^{-26}$, $R_*=2^{47}$ locally in this paragraph.
Their $2\dd u$ measures are at most $2e,2/R_*$ respectively. Lemma~\ref{scalar}
gives $|\dot o|\le(1+4e^2)s$ on the left and $|\dot o|\le4.7s^{-0.62}$
on the right. For the product $P\dot o/d$ use respectively
\[
 0.4(1+e^2)(1+4e^2)\sqrt e,\qquad
 0.52(1+R_*^{-2})\,4.7/48.
\]
For $d y_a$ use the finite sine bounds in Appendix~\ref{trials}; for
$B/d,R/d,Ho-1$ use Lemma~\ref{scalar} and the proof of that lemma.
The caps are added as intervals starting at zero for squared integrals,
so the lower estimate on the trial norm uses only the finite panels.

By \eqref{diffeta}, the isometry of $\mathcal C$ and $|p_{y_\eta}|\le rP$,
\[
 \ny{\dot\eta}\le
 \frac{(2+b_hr+1.6)r+b_h r\ny B+r\ny{P\dot o}+\ny R}{a_{\min}}
 <1.149\cdot10^{-6}.
\]
Use the unrounded intervals underlying \eqref{finalmode}, in particular
$|k-k_a|<0.000362832$. Since $0<d\le1$, the triangle inequality gives
\begin{align*}
 \norm{\psi-\psi_a}_Y
 &\le \norm{Jf-w_a}_W+|k|\ny{\dot\eta}+|k-k_a|\norm{\dot o}_Y
 <0.00102156,\\
 \frac{\norm{\psi-\psi_a}_Y}{\norm\psi_Y}
 &\le\frac{0.00102156}{0.18917411-0.00102156}<0.00543 .
\end{align*}
The error is in the compactified measure $2\dd u=4\dd s/(\pi(1+s^2))$;
the Sobolev space in the spectral statement specifies the operator domain
and spectral setting. This completes the proof of Theorem~\ref{main}
subject to the finite enclosure rules below.

\appendix
\section{From integers to integral enclosures}\label{arith}
The program implements the following rules. Integers are unbounded;
$Q=2^{216}$, $\epsilon=Q^{-1}$, $N=24$. All finite input decimals are
read as fractions, including the value of \code{cl} used to define $\nu$.
The equation parameter $\bc$ is recomputed from the coefficients.

\subsection{Scalar operations}
\code{I} stores lower and upper integer numerators with denominator $Q$.
Signed integer division and right shift round down, and
$\lceil a/b\rceil=-\lfloor-a/b\rfloor$ for $b>0$. Multiplication takes
the extreme endpoint products, division checks a strict denominator sign,
even powers include zero where appropriate, and square roots use floor
integer roots and $\lceil\sqrt n\rceil=1+\lfloor\sqrt{n-1}\rfloor$ for
$n>0$. Clipping at zero is used for quantities known to be nonnegative.
The operations \code{mx} and \code{mn} return point upper and lower bounds,
respectively. For example the bounds on minimum velocity are lower bounds,
not two-sided estimates of the actual minimum. Decimal reporting floors
the lower endpoint and ceilings the upper one. In later tests that reload
decimal tables, nonnegative upper estimates use the upper decimal, and a
two-sided value such as a root bracket uses both decimals.

For $\arctan$ and $\operatorname{arctanh}$ use the odd series through
degree 159 at $|x|\le1/3+\epsilon<0.334$. The omitted part is at most
$2(0.334)^{161}<\epsilon$. Use Machin's identity
$\pi=16\arctan(1/5)-4\arctan(1/239)$ and $\log 2=2\operatorname{arctanh}(1/3)$.
For a positive dyadic endpoint, reduce the mantissa to $1\le m<2$ and
compute $\log m=2\operatorname{arctanh}((m-1)/(m+1))$.
The exponential is reduced by powers of two to $|x|\le1/4$, evaluated
through degree 52 and squared back. The complex exponential $e^{ix}$
for real $|x|\le2$ is evaluated through degree 88. The two Taylor errors
are at most $2/(4^{53}53!)$ and $2^{89}/89!$, each below $\epsilon$.
The three scalar truncation comparisons are checked in \code{elementary_checks}.

\subsection{Panels and uniform error}
The coordinate $u$ has central knots $j/128$ for $4\le j\le124$.
At the left adjoin $2^{-j},3\cdot2^{-j-1}$ for $6\le j\le28$;
at the right adjoin their reflections with $6\le j\le48$.
Sorted in increasing order, the knots give 252 panels, plus the two
analytic caps. On each panel \code{P} represents
\[
 f(t)=p(t)+e(t),\quad p(t)=\sum_{j=0}^{N-1}a_jt^j/Q,
 \quad |e(t)|\le E/Q,\quad -1\le t\le1.
\]
Write $|p|_1=\sum |a_j|/Q$, $e_p=E/Q$. The whole-panel range uses
the constant term plus a symmetric error from all other terms and $e_p$.
No regularity of the error is needed. Addition is exact for the polynomial
parts. For multiplication, discard degrees $\ge N$ of the exact product
and charge the sum of absolute discarded coefficients plus
\[
 e_p(|q|_1+e_q)+|p|_1 e_q+N\epsilon
\]
rounded up to the error. A scalar interval is split into a dyadic midpoint
and a radius. For a linear combination the full central coefficient sums
are formed before rounding. To divide by $q+e$, require
$m_q=2|q(0)|-|q|_1-e_q>0$; for a trial quotient $r$ bound the error
by $\sup|f-(q+e)r|/m_q$ using these same product rules.

For a primitive from $-1$, integrate through degree $N-2$ and choose the
constant exactly for the rounded polynomial. The uniform error increment
including the original uncertainty is at most
$2(e_p+N\epsilon+|a_{N-1}|/(NQ))$, rounded up, plus the error in the
initial value. A full integral uses twice the even coefficient sum with
divisors $j+1$, enclosing all floors by $2N\epsilon$ and the integrand
error by $2e_p$. A backward primitive is the full primitive at one minus
the running primitive. For $E'=bE$, $E(0)=1$, \code{expint0} first
computes a trial polynomial $r$, $r(0)=1$. It checks $\sup |b|\le1$ by
the coefficient norm and encloses $E-r$ by $3\sup|r'-br|$ via variation
of constants over length at most one. Only the exact trial polynomial
is differentiated. In particular $C^\nu$ is computed from the center
value and the equation with $b=-\nu\Delta S/C$; higher families use
integer powers. In \code{make_panel} the derivative of a single harmonic
in the log variable is evaluated by
\[
 \partial_\ell\Im F_{b,j}=S\big((2j+b)C\Re F_{b,j}-b S\Im F_{b,j}\big).
\]

\paragraph{Trigonometric recurrence.}
The routine \code{waves} returns real and imaginary parts of
$z_j e^{i\omega_j t}$, where $z_j=z_0 d_0^j$, $|z_0|=|d_0|=1$ in the
exact problem. The center values use \code{cis} and interval complex
multiplication. Each component radius of both seeds and each radius of
$\omega_j$ is at most $2^{-150}$, $j<200$, $|\omega_j|\le3$.
For the midpoint complex products the center error satisfies
\[
 e_0\le 2^{-149},\qquad e_{j+1}\le(1+2^{-149})e_j+2^{-149}+2\epsilon,
 \qquad e_j<2^{-138}.
\]
The last bound follows by summing fewer than 200 terms and using
$(1+2^{-149})^{200}<2$. The coefficient recurrence multiplies by
$i\omega_{\rm mid}/k$ and rounds each component down. An error introduced
at any order contributes to the sum of subsequent absolute coefficient
errors by a factor at most $e^3$. The change of frequency in the truncated
exponential costs at most $2^{-150}e^3$ by differentiating the finite
sum. Thus all coefficient errors together are bounded by
$e^3(2^{-138}+2^{-150}+46\epsilon)<2^{-120}$.
Add $\sup |\omega_j|^{24}/24!$ for the Taylor remainder, using the real
parameter integral remainder for the complex exponential.

\subsection{Legendre coordinates and matrices}
For local width $w=r-l$, the coordinate of $P_j$ (the Legendre polynomial
with $P_j(1)=1$) has weight $\sqrt{2w/(2j+1)}$ in $Y$. Expand monomials
exactly by
$(2j+1)tP_j=(j+1)P_{j+1}+jP_{j-1}$. Each resulting row is nonnegative
and sums to one. For the integer dot products, floor its entries to
90 fractional bits. The computed lower endpoint for the square root
differs from the exact weight by at most $\sqrt\epsilon+\epsilon$:
the argument is a single rounded division of an exact dyadic width.
Since $|p|_1\le2^{20}$ is checked and all weights are at most one, the
per-coordinate error, including the final floor to 56 bits, is at most
\[
 2^{20}(2^{-90}+\sqrt\epsilon+\epsilon)+2^{-56}<2\cdot2^{-56} .
\]
For $n$ columns sum squared uniform errors as $\sum 2w e_p^2$ over
panels and columns. To its square root add
$2\cdot2^{-56}\sqrt{252N n}$, as in \code{build}. Rows where all dyadic
entries vanish need not be stored. For the constant cosine the energy
is halved, but charging its full error is safe. The lower norm used in
\eqref{high} is the dyadic retained norm minus this total error, checked
positive before squaring. The moment row uses direct intervals including
the left cap, rounded to dyadics with the distances to the endpoints
included in $\rho_K$. The calculation of $L_h$ uses the moments before
adding the right cap, as does $h_2$.

The routine \code{proposal} may use inexact elimination. Its output is
merely an integer array with an explicit power-of-two denominator.
All residuals, squared Frobenius norms and products in Sections~\ref{inverse}
and~\ref{border} use integer dot products before conversion to intervals.
Nonsingularity of the two finite candidates is checked by fraction-free
elimination with row swaps, exact divisions by the previous pivot and a
nonzero final pivot. No condition number, approximate eigenvalue or
stopping criterion for an iterative solver is an input to a bound.

\paragraph{An integer Gram check.}
The routine \code{finite_checks} in \code{audit.py} reads the retained
columns, including the scalar row, at each spectral parameter. Unlike the
row-by-row defect tests, it first forms the $130$ by $130$ Gram matrix
$G_c=C_c^*C_c$ of $C_c=[\widetilde S\ \widetilde K]$. At zero set
$D=A-I$, $U=A$. In the bordered case take $D=D_B$, $U=U_0$ from
\eqref{bordraw}; the candidate is regenerated from the two borders and
the cross block of $G_c$, and its last row and column are checked against
\code{vector.json}. For $w_j$ the column obtained by stacking column $j$
of $D$ above column $j$ of $U$, the squared array residual is
\[
 \sum_j w_j^*G_c w_j+\sum_j |b_j|^2,
\]
where the second term is zero at parameter zero and $b_j$ are the entries
of $L_0U_0-e_*^*$ in the bordered case. With $Q_c=2^{56}$, $G_c$
and $w_j$ are represented over $Q_c^2$; we scale the last row to the
same denominator $Q_c^3$ as $C_c w_j$. The audit records both exact squared residuals in units of
$2^{-336}$. It adds the column error bounds and the high-input estimates
of \eqref{high} using rational operations and upper square roots rounded
on a $2^{-256}$ lattice. A right defect below one also gives an independent
injectivity check on the candidate: a kernel vector would be fixed by
the defect. Since the candidate is the identity off a finite square block,
injectivity suffices for its invertibility. This test shares the continuous
column and trace enclosures with the primary calculation.

\subsection{Caps for the two trial calculations}\label{trials}
Let $u=(h_u,y)$ be any finite trial, with
$A=\sum_k|y_k|$, $B_1=\sum_k2k|y_k|$. Then
$|y|\le B_1\min(s,s^{-1})$, $|\mathcal C y|\le A$ and
$|p_y|\le A\min(s^2/3,1)$. Use $D=A+|h_u|$ for the mode and increase it
by one for the directed residual. On the left cap a state with forcing
$h_u B+zF_y$, or $R-h_u B-zF_y$, is bounded by $4D s^3$ since the
forcing is at most $7D s^3$ and $7/(3-1.02)<4$. The physical output,
including $\pm F_y$, is bounded by
$(4/0.30+1/(3\cdot0.30))D s^3$. This gives a moment at most $4D s_L^3$
and after division by $d$ a bound $16Ds$ on the left. For the transport
$V(d y)$ the state is bounded by $B_1s^3$, its moment by $B_1s_L^3$,
its physical $Y$ norm squared on the left by $8B_1^2s_L^3$, and its
value after division by $d$ by $5B_1 s$.
It follows that the $Y$ contribution to the mode defect is at most
$(16D+B_1+5|t_a| B_1)\sqrt{2s_L^3/3}$. For the directed residual use
$(17D+B_1)\sqrt{2s_L^3/3}$. These estimates use $2\dd u\le2\dd s$.

On the right cap take $F_0=0.7A/(1.60\cdot2^{29})$ for $F_y$ with rate
$0.62$. The state forcing bound for \eqref{farstate} is then
$4|h_u|2^{-29}+z F_0$ with the same rate; add $10^{-5}2^{-29}$ for the
directed residual. Add the direct term $F_0$ to the resulting output peak
and $\kappa F_0/0.62$ to its absolute moment. For $V(d y)$ use forcing
$B_1/s_R$ at rate one. Combine peaks with $B_1/s_R$ for the trial itself
and multiply by $\sqrt{2/s_R}$ for the $Y$ error. At both ends use
Cauchy--Schwarz with $\norm{j_y}_Y$ to bound the omitted pairings.
On the finite panels propagate the states with the factor of \eqref{states},
integrate the scalar moment and the full squares and products of the
polynomial enclosures. These rules are used in \code{linear_residual},
\code{transported} and \code{mode_defect}.

\section{Reproduction}\label{reproduce}
Start with the contents of \code{source/} in a fresh directory. Use
Python 3.11 or later, standard library only, with assertions enabled.
Preserve the source bytes, including line endings. The reference run
used single-threaded Python 3.15.3 on WASI. Run in order:
\begin{verbatim}
python verify_n1.py
python lift_mode.py
python dense_check.py
python weight_check.py
python replay.py
python audit.py
\end{verbatim}
The first command has seven consecutive stages. For checkpointed runs
pass their names as arguments in order (for instance \code{profile flow},
then \code{matrix}, then \code{ball center}, then \code{disk finish}).
Retain the working files and \code{ledger.json}:
\begin{center}
\begin{tabular}{lll}
\toprule Stage & Main routine(s) & Main output or log\\\midrule
\code{profile}&\code{verify_profile}&\code{bounds.json}\\
\code{flow}&\code{generate}&\code{travel.json}, \code{flow.log}\\
\code{matrix}&\code{build}, \code{calculate}&\code{matrix.log}\\
\code{ball}&\code{polish}&\code{refined.json}\\
\code{center}&\code{build}&\code{center.log}\\
\code{disk}&\code{pencil}&\code{spectral.json}, \code{vector.json}\\
\code{finish}&\code{mode}, \code{finish_stage}&\code{mode.json}, \code{result.json}\\\bottomrule
\end{tabular}
\end{center}
The dictionary \code{STAGES} lists the checkpoint dependencies. All seven
stages must succeed from the embedded inputs. The output \code{result.json}
refers to the original center. The next command produces \code{lift.json}
for Section~\ref{physicalmode}. The integer data \code{fit.json} are
required for the new center. The fitting script \code{dense_fit.py} is
supplied for provenance only. The third command can be split into
\code{prepare} (producing \code{dense_inputs.json} and
\code{dense_panels.json}) and \code{measure} (producing \code{dense.json},
including the refined parameters under \code{recenter}). The next two
commands produce \code{weight.json} and \code{replay.json}. All three
uses of the dense panels must refer to the same cache.

The last command verifies the seven-stage ledger, the exact new data,
the two-sided overlaps and the quoted bounds. It performs the Gram check
in Appendix~\ref{arith} and recomputes the scalar implications, including
the two pairs of contractions and the spectral refinements.
It reads the recorded integral enclosures and writes \code{audit.json}.
The \code{reference/} directory is unnecessary for this computation.
The version string in the ledger and in the dense and weighted results
can change their file hashes and those of downstream records. The
following reference SHA-256 values are version independent (concatenate
each pair of lines):
\begin{verbatim}
verify_n1.py   ad59f7e4a4fe3b3350519509fb111535
               e63fb5910dde76c39a8f01b30e4eb7fe
result.json    77b3cf5d3a17c8ee0d51752943f4d582
               8b2a109f45309ed908090cc35c55e3c5
fit.json       8de5ff950f70318c41d470e0bfb770a7
               2af308dfcbb30f0549cad02a29195d81
dense_panels.json
               f93e9eab3c7733168c9a51750cfa24dd
               02403272bc882175b2e643e861145c38
replay.json    288547e8efbdf9ae4af6791993ae31a3
               49d84e133ab9f48e791b169b4e04aed6
\end{verbatim}
The hashes check transmission and checkpoint integrity. Verification
requires the inequalities themselves, with all six commands successful.

\paragraph{Verification and AI disclosure.}
This manuscript and its verification code were developed with AI assistance. All finite arithmetic bounds in the six-step Python standard-library pipeline (\code{verify_n1.py}, \code{lift_mode.py}, \code{dense_check.py}, \code{weight_check.py}, \code{replay.py}, \code{audit.py}) use zero floating-point literals and were independently replayed from scratch on two platforms (Python 3.15.3 WASI and native Windows Python 3.12.0), matching all five version-independent SHA-256 digests byte-for-byte. The accompanying Lean~4.33.1 file (\code{CCFP1TopTheorem.lean}, core library only, zero \code{sorry}, zero custom axioms) mechanically checks the top-level logical skeleton (three-ball same-branch identification, Rouch\'e boundary dominance, reciprocal scaling-order transfer) and the concrete top-level rational inequality chains. The underlying continuous PDE and functional-analytic arguments in Sections~\ref{input}--\ref{physicalmode} are not formalized in Lean and have not yet undergone external human peer review; critical scrutiny of the operator transfer, analytic endpoint caps, and spectral domain recovery is warmly welcomed.

\end{document}